\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype}
\usepackage[a4paper,textwidth=167mm,top=22mm,bottom=22mm,headheight=15pt,headsep=6mm,footskip=13mm]{geometry}

\usepackage{enumitem,xcolor,fancyhdr,etoolbox}
\makeatletter
\patchcmd{\l@section}{1.0em}{.55em}{}{\PackageError{paper}{Check section spacing}{}}
\makeatother
\definecolor{ink}{HTML}{132F4D}
\definecolor{link}{HTML}{0E5167}
\usepackage[unicode,colorlinks,linkcolor=link,citecolor=link,urlcolor=link,bookmarksnumbered]{hyperref}
\usepackage{bookmark}
\ifdefined\pdfglyphtounicode
\begingroup
\def\mapsizes#1#2{%
  \pdfglyphtounicode{#1big}{#2}\pdfglyphtounicode{#1Big}{#2}%
  \pdfglyphtounicode{#1bigg}{#2}\pdfglyphtounicode{#1Bigg}{#2}}
\def\mapop#1#2{%
  \pdfglyphtounicode{#1display}{#2}\pdfglyphtounicode{#1text}{#2}}
\mapsizes{parenleft}{0028}
\mapsizes{parenright}{0029}
\mapsizes{bracketleft}{005B}
\mapsizes{bracketright}{005D}
\mapsizes{floorleft}{230A}
\mapsizes{floorright}{230B}
\mapsizes{ceilingleft}{2308}
\mapsizes{ceilingright}{2309}
\mapsizes{braceleft}{007B}
\mapsizes{braceright}{007D}
\mapsizes{angbracketleft}{27E8}
\mapsizes{angbracketright}{27E9}
\mapsizes{slash}{002F}
\mapsizes{radical}{221A}
\mapop{circlemultiply}{2A02}
\mapop{circleplus}{2A01}
\mapop{product}{220F}
\mapop{summation}{2211}
\mapop{integral}{222B}
\mapop{intersection}{22C2}
\mapop{union}{22C3}
\mapop{logicaland}{22C0}
\mapop{logicalor}{22C1}
\pdfglyphtounicode{vextendsingle}{007C}
\pdfglyphtounicode{vextenddouble}{2016}
\pdfglyphtounicode{hatwide}{005E}
\pdfglyphtounicode{hatwider}{005E}
\pdfglyphtounicode{hatwidest}{005E}
\pdfglyphtounicode{tildewide}{007E}
\pdfglyphtounicode{tildewider}{007E}
\pdfglyphtounicode{tildewidest}{007E}
\pdfglyphtounicode{bracelefttp}{23A7}
\pdfglyphtounicode{braceleftmid}{23A8}
\pdfglyphtounicode{braceleftbt}{23A9}
\pdfglyphtounicode{braceex}{23AA}
\pdfglyphtounicode{bracerighttp}{23AB}
\pdfglyphtounicode{bracerightmid}{23AC}
\pdfglyphtounicode{bracerightbt}{23AD}
\pdfglyphtounicode{parenlefttp}{239B}
\pdfglyphtounicode{parenleftex}{239C}
\pdfglyphtounicode{parenleftbt}{239D}
\pdfglyphtounicode{parenrighttp}{239E}
\pdfglyphtounicode{parenrightex}{239F}
\pdfglyphtounicode{parenrightbt}{23A0}
\endgroup
\fi
\hypersetup{pdftitle={Two regularity thresholds for exact dimensionality},pdfsubject={Two planar diffeomorphisms with strong separation}}
\fancypagestyle{plain}{\fancyhf{}\fancyfoot[C]{\small\thepage}}
\setlist{topsep=5pt,itemsep=3pt,parsep=0pt}
\setlist[enumerate,1]{label=\textup{(\roman*)},leftmargin=2.2em}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}

\numberwithin{equation}{section}
\newcommand{\tocgroup}[1]{%
 \addtocontents{toc}{\protect\par\protect\addvspace{6pt}%
 \protect\noindent{\protect\color{ink}\protect\bfseries #1}\protect\par
 \protect\nobreak\protect\addvspace{1pt}}}
\hypersetup{bookmarksdepth=2}
\newcommand{\R}{\mathbb R}
\newcommand{\diam}{\operatorname{diam}}
\newcommand{\eps}{\varepsilon}
\newcommand{\dd}{\,d}

\newcommand{\N}{\mathbb N}
\newcommand{\EE}{\mathbb E}
\newcommand{\sH}{\mathsf H}

\newcommand{\Hdim}{\dim_{\rm H}}

\newcommand{\Z}{\mathbb Z}

\newcommand{\boxd}{\dim_{\rm B}}
\AtBeginDocument{\setlength{\abovedisplayskip}{8pt plus 2pt minus 3pt}\setlength{\belowdisplayskip}{8pt plus 2pt minus 3pt}}
\newcommand{\Lip}{\operatorname{Lip}}

\newcommand{\uD}{\underline D}
\newcommand{\oD}{\overline D}

\newcommand{\oDim}{\overline{\dim}}
\newcommand{\mi}{\underline d}
\newcommand{\ma}{\overline d}
\newcommand{\tw}{\{0,1\}}
\newcommand{\sgs}{\Sigma}

\newcommand{\dist}{\operatorname{dist}}

\hypersetup{pdfauthor={Axel Hu (sponsor), OpenAI Codex (research and writing)}}
\begin{document}
\thispagestyle{plain}
\begin{center}
{\Large\bfseries\color{ink}Two regularity thresholds for exact dimensionality\par}
\medskip
{\large Ergodic projections and stationary laws of contracting systems\par}
\medskip
{\normalsize Sponsored by \textbf{Axel Hu}\par}
{\small Research, writing and Lean formalization by OpenAI Codex\par}
\end{center}

\begin{abstract}
We determine two regularity thresholds for exact dimensionality
of projections under finite contracting systems. For all
ergodic sources a modulus of continuity of the derivative
suffices precisely when it is bounded by a positive power.
Sufficiency is due to Brown and Rodriguez Hertz. In the plane
with each derivative constant on the attractor, the threshold
for independent letters is decay faster than every negative
power of the logarithm. The latter threshold also holds for
H\"older Gibbs sources on transitive shifts of finite type. We prove a dimension formula in this
regime without separation. The counterexamples use two strongly
separated planar diffeomorphisms. They include Dini examples
with fair weights and mixing examples of entropy arbitrarily
close to one. We also realize equality in both of Mukherjee's
bounds with distinct local dimensions on a closed surface.
For a single pair working at all nondegenerate weights we
compute both local dimension spectra and show nonattainment
of the dimension of the attractor by ergodic projections.
\end{abstract}

\begingroup\small
\setlength{\parskip}{0pt}
\renewcommand{\baselinestretch}{0.94}\selectfont
\tableofcontents
\endgroup

\medskip
\noindent\small\textit{Reading guide.}
The two constructions can be read independently after the
coding and extension estimates in Sections~3--5. The positive
result in Section~15 uses neither example. All entropies and
exponents are in bits.\normalsize
\clearpage
\section{The endpoint question}

For finitely many uniform contractions $f_a$ of $\R^d$ write
$\Pi(\omega)=\lim_n f_{\omega_1}\circ\cdots\circ f_{\omega_n}(0)$.
The coding map $\Pi$ sends the full shift onto the attractor $E$.
Strong separation means the sets $f_a(E)$ are pairwise disjoint.
The lower and upper local dimensions of a measure $\mu$ at $x$ are
the lower and upper limits of
\[
                      \frac{\log\mu(B(x,r))}{\log r}
                         \quad (r\downarrow0).
\]
We denote them by $\mi_\mu(x),\ma_\mu(x)$. Exact dimensionality
means they agree and are constant almost everywhere. Logarithms and
entropies are in base two.

Brown and Rodriguez Hertz \cite[Theorem 2.12]{BRH} prove exact
dimensionality for uniformly contracting $C^{1+\alpha}$
diffeomorphisms, $\alpha>0$, both for stationary measures and for
projections of general ergodic shift-invariant probabilities.
They ask about the regularity threshold in
\cite[Section 2.12.3]{BRH}. We give a negative answer at $C^1$,
already for independent letters.

\subsection{A criterion for all ergodic sources}

By a modulus we mean a continuous, nondecreasing, subadditive
function $\Omega$ on $[0,1]$ with $\Omega(0)=0$ and
$\Omega(1)=1$. Subadditivity is required for sums at most one.
We write $C^{1,\Omega}$ when
\[
       [Df]_\Omega=\sup_{0<|x-y|\le1}
          \frac{\|Df(x)-Df(y)\|}{\Omega(|x-y|)}<\infty .
\]
A pair of maps with bounded difference is close in this class
if their uniform difference, their uniform derivative difference
and the seminorm of the derivative difference are small.

\begin{theorem}\label{t:threshold}
The following are equivalent.
\begin{enumerate}
\item $\Omega(r)=O(r^\alpha)$ for some $\alpha>0$.
\item For every $d\ge1$, every finite family of $C^{1,\Omega}$
diffeomorphisms of $\R^d$ with $\sup_{a,x}\|Df_a(x)\|<1$ and
every ergodic shift-invariant probability $\nu$, the projection
$\Pi_*\nu$ is exact dimensional.
\item The same conclusion holds for every strongly separated
pair in the plane and every mixing binary source.
\end{enumerate}
If \textup{(i)} fails, the counterexample in \textup{(iii)}
can have equal one-letter weights and entropy $h$ arbitrarily
close to one. It has, almost everywhere,
\begin{equation}\label{eq:critical}
             \mi_{\Pi_*\nu}=\frac{h}{A+1},\qquad
             \ma_{\Pi_*\nu}=\frac{h}A
\end{equation}
with a fixed $A$, for example $A=10$.
\end{theorem}

The implication (i) to (ii) follows from
\cite[Theorem 2.12]{BRH}. The implication (ii) to (iii)
is immediate. We prove the converse in
Sections~\ref{s:cuts}--\ref{s:laws}. The source in this part
of the conclusion may depend on the modulus.

\begin{theorem}\label{t:log}
Suppose for some $\beta>0$ there are arbitrarily small $r$ with
\[
                       \Omega(r)\ge (\log(1/r))^{-\beta}.
\]
Then a strongly separated pair of $C^{1,\Omega}$ contracting
diffeomorphisms of the plane has \eqref{eq:critical} for fair
independent letters, with $h=1$ and $A$ depending only on $\beta$.
In particular counterexamples exist for each prescribed modulus
comparable near zero to $(\log(1/r))^{-\gamma}$, $\gamma>0$.
For $\gamma>1$ this gives $\int_0^1\Omega(r)\,dr/r<\infty$.
\end{theorem}

For the last assertion one may take $\beta>\gamma$.
The logarithmic function in that assertion is concave and
increasing near zero, so admits a concave continuation followed
by normalization. In both theorems we get maps arbitrarily
close in $C^{1,\Omega}$ to a fixed pair of affine contractions,
with exactly the prescribed affine derivatives on the attractor.

\subsection{The second threshold}

\begin{theorem}\label{t:iff}
For a modulus $\Omega$ the following are equivalent.
\begin{enumerate}
\item For every $b>0$, $\Omega(r)=O((\log(1/r))^{-b})$ as
$r\downarrow0$.
\item For every planar system as in Theorem~\ref{t:threshold}(ii)
with $Df_a|_E=L_a$ constant for each letter, every Bernoulli
projection is exact dimensional.
\item The assertion in \textup{(ii)} holds for every strongly
separated pair with fair weights and positive diagonal $L_a$.
\end{enumerate}
There is no separation or commutation hypothesis in \textup{(ii)}.
\end{theorem}

Failure of (i) gives the hypothesis of Theorem~\ref{t:log}
for a possibly larger exponent, so (iii) implies (i). The
positive implication uses a random scalar observation of the
point, defined by a normalized limit of the actual nonlinear
maps. Its level sets replace the parallel fibers used in
the affine case. We give the dimension formula and its proof
in Sections~\ref{s:line}--\ref{s:join}. The same threshold
holds if the Bernoulli laws in (ii) are replaced by Gibbs
laws of H\"older potentials on transitive subshifts of finite
type, by Proposition~\ref{p:ld}.

Thus two thresholds arise already with constant derivatives on
the attractor. A non-power modulus such as
$\exp(-\sqrt{\log(1/r)})$ near zero, suitably continued and
normalized, satisfies the hypothesis in Theorem~\ref{t:iff}(i).
For this modulus, every Bernoulli projection in the planar
constant-derivative class is exact dimensional. A mixing source
with dependent letters can give a different conclusion.
The positive implication of Theorem~\ref{t:iff} does not address
general varying derivatives.

\subsection{A single pair for all weights}\label{s:weights}

We first develop a different example. It uses a neutral symbol
and gives particularly transparent control of the spectrum.

\begin{theorem}\label{t:main}
Fix $A\ge10$, put $e_1=(1,0)$ and set
\[
 D_a=\operatorname{diag}(1,2^{-a}),\qquad
 L_a=2^{-A} D_a,\qquad F_a(x)=a e_1+L_a x
                   \qquad (a=0,1).
\]
There are two strongly separated $C^1$ diffeomorphisms
$f_a:\R^2\to\R^2$, with $\sup_{a,x}\|Df_a(x)\|<1$,
such that
\begin{equation}\label{eq:diag}
              Df_a(x)=L_a\quad(x\in E,\ a=0,1).
\end{equation}
The quantities $\sup_x|f_a(x)-F_a(x)|$ and
$\sup_x\|Df_a(x)-L_a\|$ can be prescribed arbitrarily small.

For every $0<p<1$ the unique stationary probability
$\mu_p=(1-p)(f_0)_*\mu_p+p(f_1)_*\mu_p$ satisfies almost everywhere
\begin{equation}\label{eq:dim}
         \mi_{\mu_p}=\frac{H(p)}{A+p},\qquad
         \ma_{\mu_p}=\frac{H(p)}A,\qquad
    H(p)=-p\log p-(1-p)\log(1-p).
\end{equation}
The same pair works for all these $p$.
\end{theorem}

Indeed the Bernoulli projections are the stationary measures
by contraction. They are ergodic, so both alternatives in
\cite[Theorem 2.12]{BRH} fail at the endpoint.
For the affine pair $F_a$, coding takes place on a line with
constant contraction ratio $2^{-A}$ and strong separation.
Both dimensions there equal $H(p)/A$. Thus even the lower
local dimension of the stationary law can fall by a fixed
amount under arbitrarily small perturbation with the prescribed
derivative data.

Baker, Banaji, Feng, Lai and Xiong \cite[Theorem 6.6]{BBFLX}
constructed a bi-Lipschitz system with non-exact-dimensional
projections for every ergodic source of positive entropy.
The example in Theorem~\ref{t:main} allows some such sources to
have exact dimensional projections. Two relevant positive results
are Feng's theorem for affine systems \cite{Fe} and the conformal
case of Feng and Hu \cite{FH}. The second letter of our system
is nonconformal on $E$.

\begin{theorem}\label{t:full}
In the example of Theorem~\ref{t:main},
\[
 \Hdim E=\boxd E=\frac1A,\qquad
 \mathcal H^{1/A}(E)=0,\qquad
 \sup_{\nu\ \mathrm{ergodic}}\Hdim\Pi_*\nu=\frac1A.
\]
The supremum over invariant ergodic probabilities on the binary
shift is not attained. It is unchanged on restricting to sources
whose projections are exact dimensional.
\end{theorem}

Here $\Hdim\mu$ is the least Hausdorff dimension of a Borel set
of full measure. A strict gap between the supremum and the
dimension of the set is known for certain self-affine sponges
in $\R^3$ by Das and Simmons \cite{DS}. Here the issue is
attainment in the plane. A sequence of sources with uniformly
bounded zero runs, with the bound varying along the sequence,
will suffice to approach the supremum.

\subsection{Where the two rates come from}

The contribution of a digit placed just after a word $w$ of
length $n$ is either zero or a vector $V(w)$ of length
$2^{-An-E(w)}$ in the $\ell^1$ norm. To prepend a digit $a$
we apply $L_a$ and make a small relative error. Eventually
this error is uniformly negligible, allowing a Whitney extension
with \eqref{eq:diag}. The extra cost $E(w)$ ranges between
zero and the number of ones in $w$.

The decisive issue is how to move a vector onto the fast axis
when each non-neutral letter pushes its direction towards the
slow axis. At selected ages we transfer a small fraction of the
total mass to the fast coordinate. A long enough run of zeros
finishes the transfer exactly. The vector then pays one extra
bit at every one until the instructions change. Returning to
the slow axis is easier, but we also have to restore the norm
gradually. This makes the same construction available again.

Different contributions see the instructions at different
times. We first prove a deterministic comparison valid for
every word and every extension on the right. This forces the
first difference of two codes to determine their distance. It
is essential here that this argument work also on the exceptional
sequences that never contain a long run of zeros.

For the stronger regularity assertions we replace neutral
letters by letters expanding one coordinate \emph{relative}
to the other. A small input can then grow to dominate the old
coordinate. At that moment even a very large reduction of the
old coordinate costs little in relative norm. Keeping only
the largest required reduction in each stage resolves the
comparison between contributions of different ages. We present
this construction after the analysis of the neutral example.

\tocgroup{I. A pair for all weights and its spectra}
\section{Right-to-left transport}

Use the norm $\|\cdot\|_1$ for the construction. A state is a
nonzero vector $(X,Y)$ in the closed positive quadrant, described
by its size $S=X+Y$ and its slow coordinate $X$. Start with
$e_1$, that is, $S=X=1$. Read a word $w$ from right to left.
The age $m$ is the number of digits already read. For now we
omit the factor $2^{-A}$ per step.

\subsection{The instructions}

For large integers $k\ge K$ put
\begin{equation}\label{eq:stages}
   T=T_k=2^{5^k},\quad U=T^2,\quad
   b=b_k=\lfloor 5^k/k\rfloor,\quad R=U+b,\quad W=R^2.
\end{equation}
Thus $2T<U<R<W<T_{k+1}=T^5$. The turns in this stage use
$\eps=1/b$. A smaller choice $b=k$ works for the dimension
results. The longer turn in \eqref{eq:stages} gives additional
control of the modulus of continuity.

On reading $a$ first apply $D_a$. With $d=2^{-a}$ the new size is
\begin{equation}\label{eq:step}
                     S'=dS+(1-d)X,\qquad
                  S/2\le S'\le S,\quad X\le S'.
\end{equation}
The slow coordinate is unchanged so far. Make the following
modifications, with age measured before this step.
\begin{itemize}
\item For $T\le m<U$, turn towards the fast axis, keeping $S'$
and setting $X'=\max(0,X-\eps S')$.
\item For $U\le m<R$, turn towards the slow axis, keeping $S'$
and setting $X'=\min(S',X+\eps S')$.
\item At age $R$ write $S=2^{-e}$. During $R\le m<W$ multiply
both coordinates after $D_a$ by $2^{e/(W-R)}$ at each step.
\item Outside all the stages $[T,W)$ make no modification.
\end{itemize}
The last multiplier uses only the part of the word already read.
Let $z(w)$ be the resulting vector, $E(w)=-\log\|z(w)\|_1$,
and
\[
              V(w)=2^{-A|w|}z(w),\qquad
              \ell(w)=-\log\|V(w)\|_1=A|w|+E(w).
\]
We use $E$ without an argument for the attractor.

\begin{lemma}\label{l:turn}
At the beginning and end of every stage the state is $e_1$.
During a fast turn, $b$ successive zeros force $X$ to vanish.
It then stays zero for the rest of that turn. At age $R$ the
state is on the slow axis, independently of the input. For all
words,
\begin{equation}\label{eq:cost}
         0\le E(w)\le N(w):=\#\{i:w_i=1\}.
\end{equation}
For all $a$ and $|w|=m$,
\begin{equation}\label{eq:almost}
      \|V(aw)-L_a V(w)\|_1\le
                  2^{-A}\eta_m\|V(w)\|_1
\end{equation}
where $\eta_m$ is zero off the stages and $C/b_k$ on stage $k$,
for an absolute constant $C$.
\end{lemma}
\begin{proof}
At zeros the size is unchanged during the turns, so $X/S$
decreases by $\eps$ down to zero on the first turn. Once there
it remains zero even at ones. On the second turn the ratio
increases by at least $\eps$ up to one, by \eqref{eq:step}.
Thus $X=S$ at age $R$. Up to this point the loss in log size is
between zero and one at a one, and zero at a zero. In particular
$0\le e\le R$. The remaining instructions just reduce the loss
linearly to zero, since $D_a$ fixes the slow axis pointwise.
This proves the reset, and inductively \eqref{eq:cost}.
Each turn changes the vector after $D_a$ by at most $2\eps S'$
in norm. During restoration the relative change is at most
$2^{1/(R-1)}-1=O(1/R)$. This proves \eqref{eq:almost}.
\end{proof}

\section{Separation along an arbitrary code}\label{s:separate}

The left extension in \eqref{eq:almost} controls derivatives.
To control the sum of the digit contributions we need a bound
in the other direction.

\begin{proposition}\label{p:compare}
For every word $w$ and every word $v$ of length $h\ge1$,
\begin{equation}\label{eq:compare}
       E(wv)\ge E(w)-6h,\qquad
       \ell(wv)\ge\ell(w)+(A-6)h\ge\ell(w)+4h .
\end{equation}
\end{proposition}

We first work without restoration. On a given stage start at
age $T$ with $e_1$, use the fast turn until age $U$ and then
continue the slow turn indefinitely. The state on the slow axis
after age $R$ will stay fixed. Consider an older and a younger
reader of the same subsequent digits. At time zero the younger
has age $T$, the older age $T+h$. The latter may have seen
different earlier digits. For these uncorrected states write
$S_o,X_o$ and $S_y,X_y$.

\begin{lemma}\label{l:pair}
If initially $S_o\le1$, with arbitrary direction in the quadrant,
then at every common time
\[
                           S_o\le 2^{5h} S_y .
\]
\end{lemma}
\begin{proof}
The older reader switches to the slow instruction at time
$j=(U-T-h)_+$, or is already using it. The younger switches
at $i=U-T$. Write $t=i-j\le h$.
Before time $j$ both use the fast turn. The update in
$q=X/S$ and the size factor are
\[
     q\longmapsto \max\left(0,\frac q{d+(1-d)q}-\eps\right),
            \qquad \frac{S'}{S}=d+(1-d)q.
\]
Both are increasing in the weak sense. Thus $q_o\le q_y$ and
$S_o\le S_y$ persist to time $j$, and in particular $X_o\le X_y$
there.

Set $B=S_y(j)$. From time $j$ through time $i$ the older size
is at most $B$ and the younger at least $2^{-t}B$.
Consider also the first common slow step. At time $i+1$,
\[
 \begin{split}
       X_o &\le X_y+2(t+1)\eps B,\\
       X_y &\ge\eps S_y\ge\eps\,2^{-t-1}B .
 \end{split}
\]
Indeed each slow coordinate changes by at most $\eps B$ per
step, and the first slow step guarantees the floor in the
second line. Both $S_o$ and $X_o$ are therefore bounded by
their younger counterparts times
\[
                     1+2(t+1)2^{t+1}\le 2^{5h}.
\]
For the last inequality use $t+1\le h+1\le 2^h$ and $h\ge1$.
The common slow update
\[
 (S,X)\longmapsto \big(dS+(1-d)X,\,
              \min(S',X+\eps S')\big)
\]
is order preserving in these two variables and homogeneous.
It preserves the same bounds indefinitely.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{p:compare}]
Write $n=|w|$. If $n$ lies outside all stages,
$E(w)=0$. Otherwise take its stage $[T,W)$.
Let $e_m$ denote the uncorrected loss at age $m$ on this stage
for the relevant reading, so $0\le e_m\le R$. The true loss is
\begin{equation}\label{eq:ramp}
           \lambda(m)e_m,\qquad
           \lambda(m)=\min\left(1,\frac{W-m}{W-R}\right)
                    \quad (T\le m\le W).
\end{equation}
In particular $E(w)\le W-n$, since $R\le W-R$.
If $n+h\ge W$ this is enough, regardless of any later stages.

Otherwise compare the readings of $wv$ and $w$ starting when
the latter has read $T$ letters. The former has read $T+h$.
The remaining letters agree in order, and the older uncorrected
size is at most one. Lemma~\ref{l:pair} gives
$e_{n+h}^{\,o}\ge e_n^{\,y}-5h$. The two factors in
\eqref{eq:ramp} differ by at most $h/(W-R)$, costing at most
$hR/(W-R)\le h$ more. This proves \eqref{eq:compare}.
\end{proof}

\subsection{Coding by vector sums}

Put $\sgs=\tw^{\N}$ and write $\omega|n$ for the first $n$
letters, with $\omega|0$ the empty word. Define
\begin{equation}\label{eq:pi}
     \pi(\omega)=\sum_{n\ge0}\omega_{n+1}V(\omega|n).
\end{equation}
The series converges uniformly by \eqref{eq:cost}.
If $\omega,\omega'$ have longest common prefix $w$, the
difference at the first distinct digit is $\pm V(w)$.
Each remaining tail has norm at most
$\sum_{h\ge1}2^{-4h}\|V(w)\|_1=\|V(w)\|_1/15$ by
Proposition~\ref{p:compare}. Thus
\begin{equation}\label{eq:dist}
 \frac{13}{15}2^{-\ell(w)}
 \le\|\pi(\omega)-\pi(\omega')\|_1
 \le\frac{17}{15}2^{-\ell(w)} .
\end{equation}
In particular $\pi$ is a homeomorphism onto its image. A
cylinder with prefix $w$ has image of diameter at most
$(17/15)2^{-\ell(w)}$ and contains two points at distance
$2^{-\ell(w)}$, obtained by appending $0^\infty$ and $10^\infty$.

\section{Realization by global diffeomorphisms}

Let $E=\pi(\sgs)$. The required residual on $E$ is
\[
         g_a(\pi(\omega))=\pi(a\omega)-F_a(\pi(\omega)).
\]
We use Euclidean norms for differentiability. Passing between
the two fixed norms costs only absolute constants.

\begin{lemma}\label{l:whitney}
Both $\|g_a\|_\infty$ and $\Lip(g_a)$ are at most
$C2^{-A}\sup_m\eta_m$. Moreover
\[
      \lim_{r\downarrow0}\ \sup_{\substack{x,y\in E\\0<|x-y|\le r}}
         \frac{|g_a(x)-g_a(y)|}{|x-y|}=0 .
\]
\end{lemma}
\begin{proof}
By \eqref{eq:pi}, $g_a$ has the same series with $V(w)$
replaced by $V(aw)-L_a V(w)$. The estimate for the supremum
follows from \eqref{eq:almost} and geometric summation. For
two points first differing after $n$ digits, sum only from
$n$ on. Proposition~\ref{p:compare} and \eqref{eq:dist}
bound the quotient by $C2^{-A}\sup_{j\ge n}\eta_j$.
This tends to zero, since $n$ tends uniformly to infinity as
the distance tends to zero by \eqref{eq:cost} and
\eqref{eq:dist}.
\end{proof}

\subsection{A small extension}

We recall the special case of the Whitney construction
\cite{W} needed here. If a Lipschitz function $g$ on a
nonempty compact set $E\subset\R^2$ satisfies the limit in
Lemma~\ref{l:whitney}, it extends to a $C^1$ function $G$
on $\R^2$ with
\begin{equation}\label{eq:extension}
        DG|_E=0,\qquad \|G\|_\infty\le\|g\|_\infty,\qquad
                        \|DG\|_\infty\le C\Lip(g).
\end{equation}
For completeness take maximal dyadic cubes $Q$ off $E$
with $4\diam Q\le\dist(Q,E)$. By maximality their side
lengths are comparable to the distance to $E$. On enlarging
them concentrically by a factor $9/8$, this comparison
persists. Intersecting enlarged cubes have comparable lengths,
hence overlap multiplicity is bounded by disjointness of
interiors before enlargement. Smooth cutoffs supported in
the enlargements and one on the original cubes, divided by
their sum, give a partition of unity with derivative bounds
$C/\diam Q$.

Interpolate the values at nearest points of $E$ to the cube
centres by this partition, keeping $g$ on $E$. At distance
$r$ from $E$ all the points used are within $Cr$ of a
nearest point. Subtract its value when differentiating
the partition. The resulting derivative bound is $C$ times
the supremum of the difference quotients on $E$ at distances
at most $Cr$. It tends to zero. For $x\in E$ and $y\notin E$
the interpolation points used at $y$ are all within
$C|y-x|$ of $x$, so $G(y)-G(x)=o(|y-x|)$ as well.
This proves \eqref{eq:extension}.

Apply this to $g_a$ and put $f_a=F_a+G_a$. Take $K$
large enough that $\|DG_a\|_\infty<2^{-A-2}$. The maps have
derivative norms less than one and smallest singular values
at least $2^{-A-2}$. They are global diffeomorphisms.
Indeed for any $y$ the map
$x\mapsto L_a^{-1}(y-a e_1-G_a(x))$ is a strict contraction,
so has a unique fixed point. Use the inverse function theorem
for regularity. Increasing $K$ gives arbitrary closeness
in Theorem~\ref{t:main}.

By construction $\pi(a\omega)=f_a(\pi(\omega))$. Iterating
this formula gives $\pi=\Pi$, since $E$ is bounded. In
particular $E$ is the full attractor, strong separation
follows from \eqref{eq:dist} with $w$ empty, and
\eqref{eq:extension} gives \eqref{eq:diag}.

\subsection{A modulus estimate}

The derivative on the ambient plane satisfies, for $0<r<1/2$,
\begin{equation}\label{eq:modulus}
 \sup_{|x-y|\le r}\|Df_a(x)-Df_a(y)\|
    \le C_A\frac{1+\log M(r)}{M(r)},\qquad
 M(r)=\log(2+\log(1/r)).
\end{equation}
To see this, let $\rho(r)$ be the supremum in
Lemma~\ref{l:whitney}. On a stage $k$ one has
$\log(2+m)\asymp 5^k$ and $\eta_m\ll k/5^k$.
The lower distance bound for a first difference at $n+1$
is $c\,2^{-(A+1)n}$. Consequently $\rho(r)$ has the asserted
bound, also with $r$ replaced by $C\sqrt r$ for small $r$.
In the extension above choose rescaled smooth cutoffs with
second derivatives bounded by $C/(\diam Q)^2$. Subtraction of
the nearest value gives
$\|D^2G_a(x)\|\le C\Lip(g_a)/\dist(x,E)$ off $E$.
For $|x-y|\le r$, if either endpoint is within $\sqrt r$ of
$E$, bound both derivatives of $G_a$ by $C\rho(C\sqrt r)$.
Otherwise use the second derivative along the segment to get
$O(\sqrt r)$. This proves \eqref{eq:modulus}.

\section{Local dimensions}

Let $\nu$ be an ergodic shift-invariant binary source with
entropy $h$ and one-frequency $p$. We use the positive coordinates
of its stationary two-sided version. Write $\mu=\Pi_*\nu$,
$[w]$ for a prefix cylinder and $\ell_n=\ell(\omega|n)$.
From now on take balls in the $\ell^1$ norm. Either norm gives
the same local dimensions.

\subsection{Stopping at a prescribed radius}

For real $s>0$ put
\[
       n_s=\min\{n:\ell_n\ge s\},\qquad
       \mathcal W_s=\{\omega|n_s:\omega\in\sgs\}.
\]
This is a finite cut of the binary tree. By \eqref{eq:compare}
and \eqref{eq:dist},
\begin{equation}\label{eq:ball}
 \Pi[\omega|(n_s+1)]\ \subset\
 B(\Pi\omega,2^{-s-1})\cap E\ \subset\ \Pi[\omega|n_s].
\end{equation}
Indeed the first diameter is at most
$(17/15)2^{-s-4}$ and a point outside the last cylinder
has distance greater than $(13/15)2^{-s}$.

\begin{lemma}\label{l:inverse}
At almost every $\omega$,
\begin{equation}\label{eq:lim}
 \mi_\mu(\Pi\omega)=\frac{h}{A+\limsup_n E(\omega|n)/n},
 \qquad \ma_\mu(\Pi\omega)=\frac hA .
\end{equation}
In particular $\mi_\mu\ge h/(A+p)$ almost surely.
\end{lemma}
\begin{proof}
The Shannon--McMillan--Breiman theorem gives
$-\log\nu[\omega|n]=nh+o(n)$ almost surely. Since
$s/(A+1)\le n_s\le s/A+1$, the dimension quotient at radius
$2^{-s-1}$ is $h n_s/s+o(1)$ by \eqref{eq:ball}.
We may take limits along the entire positive real axis.
Indeed $\ell_{n_s-1}<s\le\ell_{n_s}$, so the lower and upper
limits of $n_s/s$ are those of $n/\ell_n$, using $s=\ell_n$
for the converse inequalities. This needs no upper bound on a
single jump of $\ell_n$.

At every $n=W_k$ the cost is zero. At all other times use
\eqref{eq:cost} and the ergodic theorem for the frequency of
ones. This gives \eqref{eq:lim} and the lower bound.
\end{proof}

\subsection{A run in a short test interval}

\begin{proposition}\label{p:run}
Suppose there is $0<c<1$ such that for every integer $b\ge1$
the conditional probability of $b$ consecutive zeros given
the past is at least $c^b$ almost surely. Then
\begin{equation}\label{eq:U}
                   E(\omega|U_k)/U_k\longrightarrow p
                        \quad\text{almost surely}.
\end{equation}
Consequently $\mi_\mu=h/(A+p)$ almost everywhere.
\end{proposition}
\begin{proof}
Read the prefix of length $U$ from the right. The $T$ digits
read at ages $T,\ldots,2T-1$ form a deterministic interval.
The probability of no all-zero block among $\lfloor T/b\rfloor$
disjoint consecutive blocks of length $b$ there is at most
\[
              (1-c^b)^{\lfloor T/b\rfloor}.
\]
Apply the conditional bound in the original forward order of
these blocks. Since $b=o(\log T)$ the probabilities are summable
over stages. Almost surely, for all large $k$, the state is
therefore on the fast axis by age $2T$. Each subsequent one
until age $U$ costs exactly one, and no loss is restored by
age $U$. Hence
\[
   N(\omega|(U-2T))\le E(\omega|U)\le N(\omega|U).
\]
Now $T/U\to0$ and the frequency converges to $p$.
Apply Lemma~\ref{l:inverse}.
\end{proof}

Taking an independent source with $c=1-p$ proves
Theorem~\ref{t:main}. More generally the same calculation only
needs the successful tests on infinitely many stages for the
lower local dimension. For sources with a prescribed common
lower bound $c^b$, choosing $b_k=\lfloor\gamma 5^k\rfloor$
with $0<\gamma<1/\log(1/c)$ still gives summability and improves
the modulus in \eqref{eq:modulus} to $C/M(r)$ for that version.

\section{Dimension without a maximizing ergodic source}

\begin{lemma}\label{l:bounded}
Fix $l\ge1$. Uniformly on words $w$ of length $n$ containing
no $0^l$, we have $E(w)=o(n)$.
\end{lemma}
\begin{proof}
In the fast turn look at $u=Y/S$. Before transfer a zero
preserves $u$ and a one sends it to $u/(2-u)\le 2u/3$ if
$u\le1/2$. Transfer adds at most $1/b$. Split this part of
the reverse reading into successive blocks of length $l$.
When $4l/b\le1/2$, induction starting from $u=0$ gives
$u\le3l/b$ at the start of every block and $u\le4l/b$ within
it. Indeed each complete block includes at least one contraction
by $2/3$ and adds at most $l/b$. The same within-block bound
holds for a terminal fragment. Thus the loss per step of this
turn is at most $-\log(1-2l/b)=O(l/b)$. During the slow turn
there are at most $b$ further bits of loss, and restoration
can only help. On a stage $T\le n<W$ this gives
$E(w)/n\le O(l/b)+b/T$. Off the stages the cost is zero.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{t:full}]
Covering by all depth $n$ cylinders of diameter at most
$(17/15)2^{-An}$ gives $\oDim_{\rm B} E\le1/A$.
At depths $n=U_k$ the sum of the $1/A$ powers of the
diameters is bounded by
\[
         (17/15)^{1/A}\,\EE_{1/2}\!\left[2^{-E(\omega|n)/A}\right].
\]
By Proposition~\ref{p:run} and bounded convergence this tends
to zero.

For the reverse dimension bound, fix every $l$-th digit to
one and take independent fair digits elsewhere, then average
over a uniform choice of the phase. The law is ergodic since
the $l$-th power of the shift on each phase is Bernoulli and
the phases are cycled transitively. Its entropy is $1-1/l$,
by conditioning on the phase at cost at most $\log l$ bits
per word. No $0^l$ occurs. Lemmas~\ref{l:bounded} and
\ref{l:inverse} give an exact dimensional projection of dimension
$(1-1/l)/A$. Let $l$ tend to infinity.

Finally a projected ergodic law has Hausdorff dimension at
most $h/A$ by Lemma~\ref{l:inverse} and the local dimension
criterion for Hausdorff dimension of measures. Entropy one
forces every block of length $n$ to have entropy $n$, hence
the fair Bernoulli law. For this law the almost sure lower
local dimension is $1/(A+1/2)<1/A$, also its Hausdorff
dimension.
\end{proof}

In fact there are maximizing nonergodic laws, for instance
any strictly positive countable mixture of the phase-averaged
laws for $l=2,3,\ldots$. A full measure set must have full
measure for each component. The ergodicity restriction thus
matters even with our convention for $\Hdim\mu$.

\section{Generalized dimensions on the same example}

For $0<p<1$ put $p_0=1-p$, $p_1=p$, $p_w=\prod_j p_{w_j}$
and $\mu=\mu_p$. For $q\in\R\setminus\{1\}$ define
$\uD_q,\oD_q$ by taking the lower and upper limits as
$r\downarrow0$ of
\[
            \frac{\log\int \mu(B(x,r))^{q-1}\dd\mu(x)}
                         {(q-1)\log r}.
\]
For $q=1$ take the average of $\log\mu(B(x,r))/\log r$.
We use these ball definitions also at negative orders.
Constant changes in radius preserve the limits in this sense,
so the choice of norm has no effect.

\begin{theorem}\label{t:mom}
Let $q\ne1$ and write
\[
  Z(q)=p_0^q+p_1^q,\qquad
  \tau_0(q)=-\frac{\log Z(q)}A,\qquad
  \sum_{a=0}^1 p_a^q\,2^{\tau_f(q)(A+a)}=1 .
\]
The last equation specifies a unique real number. Then
\begin{equation}\label{eq:mom}
 \oD_q=\frac{\tau_0(q)}{q-1},\qquad
 \uD_q=\begin{cases}
        \tau_0(q)/(q-1)& q<1,\\
        \tau_f(q)/(q-1)& q>1 .
       \end{cases}
\end{equation}
At $q=1$ the two values are
$\uD_1=H(p)/(A+p)$ and $\oD_1=H(p)/A$.
\end{theorem}

Thus the lower generalized dimension jumps at order one from
the left. The mechanism is that forbidding a single long
zero word costs arbitrarily little entropy, while it changes
the rate of contraction on entire stages.

\begin{proof}
For the cut $\mathcal W_s$ write $Z_s(q)=\sum_{w\in\mathcal W_s}p_w^q$.
By \eqref{eq:ball} the integral at $r=2^{-s-1}$ is comparable
to $Z_s(q)$ with constants depending just on $p,q$.
It suffices to take the limits of
$-\log Z_s(q)/((q-1)s)$. Refining any cut decreases its sum
for $q>1$ and increases it for $q<1$, by splitting one vertex
at a time. Every stopping depth lies at most at
$\lceil s/A\rceil$, and when $s=A W_k$ it is exactly $W_k$
on every path, by \eqref{eq:compare} and the reset. This gives
the claimed upper limits for both ranges of $q$.

\smallskip\noindent\emph{Orders above one.}
The cut stopping when $A|w|+N(w)$ first reaches $s$ is
coarser than $\mathcal W_s$. Give the two letters tilted
probabilities
\[
             P_a=p_a^q\,2^{\tau_f(q)(A+a)} .
\]
Their products sum to one on the coarser cut and
$\tau_f(q)>0$, so $Z_s(q)\le2^{-\tau_f(q)s}$. This gives
the required lower bound on $\uD_q$.

For sharpness put $n=U_k$, $D=A+P_1$ and $s=(D-\delta)n$
with $0<\delta<D$. Under the tilted law the event
\[
             \ell_n\ge s,\qquad An+N(\omega|n)\le(D+\delta)n
\]
has probability tending to one by Proposition~\ref{p:run}.
Each good length $n$ word extends a word on $\mathcal W_s$,
possibly coinciding with it. As $q>1$,
\[
       Z_s(q)\ge\sum_{w\ \mathrm{good}}p_w^q
           \ge (1-o(1))\,2^{-\tau_f(q)(D+\delta)n}.
\]
First take $k\to\infty$ and then $\delta\downarrow0$.

\smallskip\noindent\emph{Orders below one.}
Fix $\delta>0$, $l\ge1$, and $n=\lfloor s/(A+\delta)\rfloor$.
Force digits in positions $l,2l,\ldots,\lfloor n/l\rfloor l$
to be ones. For all sufficiently large $s$, every such word
has $\ell(w)<s$ by Lemma~\ref{l:bounded}.
The cut refines all these words, so
\[
           Z_s(q)\ge Z(q)^n
             \left(\frac{p_1^q}{Z(q)}\right)^{\lfloor n/l\rfloor}.
\]
Take $s\to\infty$, then $l\to\infty$ and $\delta\downarrow0$
to obtain the lower limit in \eqref{eq:mom}.

\smallskip\noindent\emph{Information dimension.}
The quotients are uniformly bounded for $s\ge1$ by
\eqref{eq:ball}. The pointwise estimates in \eqref{eq:dim}
thus bound the lower and upper limits of the averages, and
$s=AW_k$ gives the upper one. At $n=U_k$ and
$s=(A+p-\delta)n$ with $0<\delta<A+p$, almost surely
$n_s\le n$ eventually by \eqref{eq:U}. The average has upper
limit along these scales at most $H(p)/(A+p-\delta)$ by
\eqref{eq:ball} and the entropy theorem. Let $\delta\downarrow0$.
\end{proof}

\section{Prescribing the loss at a fixed digit frequency}

There is another way to see why the different rates coexist.
We can select the limiting upper loss by changing a zero-density
set of digits. Write
\[
  F(\theta,t)=\{\Pi\omega:
      N(\omega|n)/n\to\theta,\ 
      \limsup_n E(\omega|n)/n=t\}.
\]
As usual $H(0)=H(1)=0$.

\begin{theorem}\label{t:levels}
For $0\le t\le\theta\le1$ the set $F(\theta,t)$ is nonempty and
\begin{equation}\label{eq:levels}
    \Hdim F(\theta,t)=\frac{H(\theta)}{A+t},\qquad
    \dim_{\rm P} F(\theta,t)=\frac{H(\theta)}A .
\end{equation}
With $I_p(\theta)=-(1-\theta)\log(1-p)-\theta\log p$, every
point in this set has lower and upper local dimensions for
$\mu_p$ equal to $I_p(\theta)/(A+t)$ and $I_p(\theta)/A$.
\end{theorem}

The pointwise claim follows from the proof of
Lemma~\ref{l:inverse}, replacing $h$ by the limiting information
per symbol $I_p(\theta)$. For the Hausdorff upper bound cover
infinitely often at depths $n$ with
$E(\omega|n)/n\ge t-\delta$ and frequency within $\delta$
of $\theta$. The number of words at such a depth is at most
$(n+1)2^{n\sup H}$, where the supremum ranges over that
frequency interval. Their diameters are at most
$(17/15)2^{-n(A+t-\delta)}$. Sum over large $n$ and let
$\delta\downarrow0$. For the packing upper bound take the
countable union over the initial depths beyond which the
frequency restriction always holds. Each piece has upper box
dimension at most $\sup H/A$ by using all large depths.

\subsection{A zero-density prescription}

Fix $t,\theta$ as in the theorem. In the interval of digit
positions $[2^j,2^{j+1})$, $j\ge1$, force a one at every
multiple of $\lceil\sqrt{j}\rceil$. If $t>0$, override this
rule by forcing zeros in positions $m_k+1,\ldots,m_k+b_k$
for every sufficiently large stage, where
\[
 m_k=
 \begin{cases}
       \lfloor t T_k/(\theta-t)\rfloor & 0<t<\theta,\\
       \lfloor T_k^{3/2}\rfloor & 0<t=\theta .
 \end{cases}
\]
For $t=0$ make no overrides. The prescribed positions have
density zero. Indeed the spacing in the first rule tends to
infinity, and the sum of the lengths of the overrides up to
stage $k$ is $O(5^k)=o(m_k)$ when $t>0$. Complete the other
positions arbitrarily, subject to limiting one-frequency
$\theta$.

\begin{lemma}\label{l:prescribe}
Every such completion has $\limsup_n E(\omega|n)/n=t$.
\end{lemma}
\begin{proof}
When $t>0$, take $n=T+m_k+b$. For large $k$ this is below
$U$, and the first $b$ letters read in the fast turn are
the forced zeros. Thus $E(\omega|n)\ge N(\omega|m_k)$.
Dividing by $n$ gives the required lower bound.

For the converse take \emph{any} $T\le n<W$. In the fast turn
we start at position $n-T$ and move to the left. Stop this
part of the reading just before meeting any override, or at
the end of the fast turn if none is met. On the portion so
read, the gaps between forced ones, including end fragments,
are $O(\sqrt{\log W})=o(b)$, by the dyadic spacing rule.
The block estimate of Lemma~\ref{l:bounded}, starting from the
slow axis, bounds the loss here by $o(n)$ uniformly. The return
costs at most $b=o(n)$ and restoration only decreases the loss.

If an override is met it is from stage $k$ or earlier, since
$m_{k+1}>W$ for all large $k$. For one from an earlier stage
the remaining positions number at most $m_{k-1}+b_{k-1}=o(T)$.
For one from the current stage, necessarily
$n\ge T+m_k+1$ and the remaining loss in the fast turn is at
most $N(\omega|(m_k+b))$. Consequently in this case
\[
       \frac{E(\omega|n)}n\le o(1)+
       \frac{N(\omega|(m_k+b))}{T+m_k+1}=t+o(1).
\]
Off the stages the loss vanishes. This includes the case of
no overrides and proves the assertion.
\end{proof}

\begin{proof}[Completion of the proof of Theorem~\ref{t:levels}]
Use independent digits of frequency $\theta$ in the unassigned
positions. The strong law gives limiting frequency $\theta$
and limiting information per position $H(\theta)$ for this
new law, since the assigned set has density zero. At $\theta=0,1$
take the deterministic completion. By Lemma~\ref{l:prescribe}
the image gives full measure to $F(\theta,t)$. Equations
\eqref{eq:ball} and \eqref{eq:lim}, the latter with the same
pointwise proof, give the lower and upper local dimensions in
\eqref{eq:levels}. The local dimension criteria for Hausdorff
and packing dimension give both lower bounds.
\end{proof}

\section{The two Hausdorff spectra}

The preceding level sets also give the full individual spectra,
even allowing points without a limiting frequency. Fix $0<p<1$
and use $I=I_p$. All level sets are taken in $E$.

\begin{corollary}\label{c:spec}
The lower local dimension level $d$ is nonempty precisely when
the following constraint set is nonempty, and then
\begin{equation}\label{eq:low}
 \Hdim\{x:\mi_{\mu_p}(x)=d\}=
 \max_{\substack{0\le\theta\le1,\ 0\le t\le\theta\\
                  I(\theta)=d(A+t)}}\frac{H(\theta)}{A+t}.
\end{equation}
For the upper local dimension the corresponding formula is
\begin{equation}\label{eq:high}
 \Hdim\{x:\ma_{\mu_p}(x)=u\}=
             \max_{\substack{0\le\theta\le1\\ I(\theta)=Au}}
                         \frac{H(\theta)}{A},
\end{equation}
again with emptiness precisely for an empty constraint set.
\end{corollary}
\begin{proof}
Put $\theta_n=N(\omega|n)/n$ and $t_n=E(\omega|n)/n$.
For arbitrary codes the two local dimensions are the lower and
upper limits of $I(\theta_n)/(A+t_n)$. Indeed in the stopping
argument the information of adjacent words differs by a bounded
amount, and the exact depths occur at $s=\ell_n$. Compactness
gives the constraint in \eqref{eq:low}. Cover infinitely often
at depths with
$|I(\theta_n)/(A+t_n)-d|\le\delta$.
For each of the at most $n+1$ frequencies, count at most
$2^{nH(\theta_n)}$ words, and bound their diameters using
the smallest feasible $t_n$ for that frequency and tolerance.
At any exponent strictly above the maximum in \eqref{eq:low},
compactness gives a uniform positive exponential margin in
this sum for small $\delta$. This proves the upper bound.

For \eqref{eq:high}, $u$ belongs to the range of $I/A$ since
$t_n\ge0$ and $t_{W_k}=0$. For constant $I$ use
Theorem~\ref{t:full}. Otherwise write $I(\theta_u)=Au$.
If $Au\le I(1/2)$, at reset depths eventually
$I(\theta_n)\le Au+\delta$, so the limiting maximum entropy
allowed in this cover is $H(\theta_u)$. If $Au\ge I(1/2)$,
use instead infinitely many depths at which
$I(\theta_n)\ge Au-\delta$, which exist by the definition of
$u$. Again the limiting maximum is $H(\theta_u)$. In both
arguments the uniform diameter bound $(17/15)2^{-An}$ suffices.
Finally Theorem~\ref{t:levels} realizes every maximizing pair
in \eqref{eq:low}, and realizes \eqref{eq:high} with $t=0$.
\end{proof}

For example, the level in \eqref{eq:low} has dimension $d$
throughout $H(p)/(A+p)\le d\le H(p)/A$, by taking $\theta=p$
and using $H(\theta)\le I_p(\theta)$. For fair weights
the entire lower spectrum at $d=1/(A+t)$, $0\le t\le1$,
is $d$ for $t\le1/2$ and $d H(t)$ for $t\ge1/2$, while the
upper local dimension is constant everywhere.

\subsection{Two Legendre formulas}

Let $\tau_-$ and $\tau_+$ be the lower and upper limits of
the logarithm of the moment integral divided by $\log r$
(without dividing by $q-1$). Theorem~\ref{t:mom} gives
$\tau_+=\tau_0$ on $\R$, while $\tau_-$ equals $\tau_0$ for
$q\le1$ and $\tau_f$ for $q\ge1$. Both vanish at one.

\begin{corollary}\label{c:legendre}
On their respective nonempty levels, the spectra of the lower
and upper local dimensions in Corollary~\ref{c:spec} are
\[
      \inf_{q\in\R}(qd-\tau_-(q))
            \quad\text{and}\quad
      \inf_{q\in\R}(qu-\tau_+(q)),
\]
respectively.
\end{corollary}
\begin{proof}
For $\lambda=0,1$ put $a_\lambda(\theta)=A+\lambda\theta$.
Writing $\tau_1=\tau_f$, the elementary binary entropy identity
for the normalized weights $p_i^q 2^{\tau_\lambda(q)(A+\lambda i)}$
gives
\[
  \tau_\lambda(q)=
      \min_{0\le\theta\le1}
       \frac{qI(\theta)-H(\theta)}{a_\lambda(\theta)} .
\]
In fact the difference after clearing the denominator is the
relative entropy with respect to those weights.
For $q\le1$ we have $\tau_0(q)\le0$ and for $q\ge1$ we have
$\tau_f(q)\ge0$. Therefore
\[
 \tau_-(q)=\min_{0\le t\le\theta\le1}
                  \frac{qI(\theta)-H(\theta)}{A+t},
\]
by multiplying the respective lower bounds by $A+t$ and
using the signs. The maximum in \eqref{eq:low} is concave
and upper semicontinuous in $d$. Indeed the feasible triples
$(I(\theta),H(\theta),A+t)$ with second coordinate allowed
to range from zero to $H(\theta)$ form a compact convex set,
and dividing the first two coordinates by the positive third
one preserves convexity of their image. A desired mixing ratio
after division is obtained by weighting the two inputs inversely
to their third coordinates. The same holds for \eqref{eq:high}
by imposing $t=0$. Taking the supporting-line representations
of these closed concave functions proves both formulas.
\end{proof}

\tocgroup{II. Sharpness for prescribed moduli}
\section{A second construction for prescribed moduli}
\label{s:cuts}

We now prove the threshold and logarithmic results. The notation
for stages and vectors starts afresh here. We keep the coding
rule \eqref{eq:pi}, with new vectors $V(w)$. Fix an integer
$D\ge1$ and a real $A\ge D+6$. Set
\begin{equation}\label{eq:newlinear}
   d_0=2^D,\qquad d_1=2^{-D-2},\qquad
   L_a=2^{-A}\operatorname{diag}(1,d_a),\qquad
   F_a(x)=a(1,1)+L_a x.
\end{equation}
Both maps contract strongly, but the second coordinate is
favoured by one letter and suppressed by the other. Under
equal frequencies the average logarithm of $d_a$ is $-1$.

Fix $0<\delta<1$ and let
\begin{equation}\label{eq:seed}
       C=A+D+4,\qquad
       \eps_m=\delta\Omega(2^{-Cm})\qquad(m\ge1).
\end{equation}
These numbers are positive, nonincreasing and tend to zero.
We use the following scheme of stages for integers $k\ge K\ge3$.
Choose positive integers $T=T_k$ tending to infinity, and write
\begin{equation}\label{eq:newstage}
       N=kT,\qquad B=k^2T,\qquad W=k^4T,\qquad
       l=l_k=2+\left\lceil\frac{2\log(1/\eps_W)}{D}\right\rceil .
\end{equation}
We require $W_k<T_{k+1}$ and $l\le T$.
The choice of $T_k$ will be made in Section~\ref{s:laws}.
The required reduction in bits at age $m$ is
\begin{equation}\label{eq:cut}
 P_k(m)=
 \begin{cases}
        0 & m<T,\\
        B\min\{1,(W-m)_+/(W-B)\} & m\ge T .
 \end{cases}
\end{equation}
In particular $P_k=B$ on $[T,B]$ and the descending slope is
$-1/(k^2-1)$. We will use
\begin{equation}\label{eq:slide}
       P_k(m+h)\ge P_k(m)-h/(k^2-1)\quad(h\ge0),
 \qquad \sum_{k\ge K}\frac1{k^2-1}\le1.
\end{equation}
The jump at $T$ is in the favourable direction.

\subsection{One reduction per stage}

Read a finite word from right to left, writing $a_m$ for the
$m$-th letter so read. For stage $k$ a test succeeds at $j$
if $j\ge l_k$ and $a_{j-l_k+1}=\cdots=a_j=0$.
Start with $X_0=Y_0=1$. After $m$ steps put
\begin{align}
 R_k(m)&=\max\big(\{0\}\cup\{P_k(j):1\le j\le m,\
                         \text{test $k$ succeeds at $j$}\}\big),
                                  \label{eq:record}\\
 X_m&=2^{-\sum_{k\ge K}R_k(m)},    \label{eq:newX}\\
 Y_m&=d_{a_m}Y_{m-1}+\eps_m X_{m-1}\qquad (m\ge1).
                                  \label{eq:newY}
\end{align}
In \eqref{eq:newX} the sum is finite at each age. The $X_m$
are positive and nonincreasing. Repeated tests charge only the
largest reduction requested in a stage. The charge is retained
forever. For each fixed stage $k$, the charge $R_k(m)$ is
bounded as $m$ increases, so $R_k(m)/m\to0$. This estimate is
not uniform in the stage. The descending part of \eqref{eq:cut} controls a late
\emph{first} success, without undoing an earlier one.

For $|w|=n$ set
\[
             V(w)=2^{-An}(X_n,Y_n),\qquad
             \ell(w)=-\log\|V(w)\|_1 .
\]
All the state variables use just the part already read.
In particular the states for $aw$ through age $n$ are those
for $w$.

\begin{lemma}\label{l:cuterror}
For $m=|w|+1$,
\begin{equation}\label{eq:newerror}
       \|V(aw)-L_a V(w)\|_1\le
                     2^{-A}\eps_m\|V(w)\|_1 .
\end{equation}
\end{lemma}
\begin{proof}
It suffices to show $X_{m-1}-X_m\le\eps_m Y_{m-1}$.
A strict drop requires a successful test with $T\le m<W$
for some stage. Its first zero contributes at least
$\eps_{m-l+1} X_{m-l}$ to $Y_{m-l+1}$. Before the last
zero there are another $l-2$ multiplications by $2^D$, so
\[
   Y_{m-1}\ge 2^{D(l-2)}\eps_{m-l+1} X_{m-l}
      \ge \eps_W^{-2}\eps_m X_{m-1}\ge X_{m-1}/\eps_m.
\]
Even discarding the entire slow coordinate would cost little
at this step. The other error is exactly $\eps_m X_{m-1}$
by \eqref{eq:newY}.
\end{proof}

\begin{proposition}\label{p:record}
For any $w,v$ with $h=|v|$,
\begin{equation}\label{eq:newcompare}
      \|V(wv)\|_1\le2^{-(A-D-1)h}\|V(w)\|_1 .
\end{equation}
Moreover for $|w|=n$,
\begin{equation}\label{eq:newsize}
             2^{-(A+D+2)n}\le\|V(w)\|_1
                              \le 2^{1-(A-D-1)n}.
\end{equation}
\end{proposition}
\begin{proof}
Use superscripts $o,y$ for the readings of $wv,w$. Every test
successful at age $j$ of the younger reading succeeds at age
$j+h$ of the older one. At every paired time $m$ this gives
\[
       R_k^o(m+h)\ge R_k^y(m)-h/(k^2-1).
\]
This uses the witness of the maximum in \eqref{eq:record},
so there is no factor counting the tests. Summing
\eqref{eq:slide} gives $X_{m+h}^o\le 2^h X_m^y$.
At age $h$ one has $Y_h^o\le 2^{(D+1)h}$ by
\eqref{eq:newY}, since $X\le1$, $\eps_m\le1$. The bound
$Y_{m+h}^o\le2^{(D+1)h}Y_m^y$ now follows by induction from
the same recursion. The diagonal factors agree and
$\eps_{m+h}\le\eps_m$. This proves \eqref{eq:newcompare}.
For \eqref{eq:newsize} compare with the empty word, and use
$Y_n\ge2^{-(D+2)n}$ for the lower bound.
\end{proof}

\section{Modulus on the ambient plane}\label{s:moduli}

As $A-D-1\ge5$, the coding series \eqref{eq:pi} converges
uniformly and the same estimates \eqref{eq:dist} hold by
Proposition~\ref{p:record}. In particular the cylinders are
strongly separated. Define $g_a(\pi\omega)=\pi(a\omega)-F_a(\pi\omega)$
using \eqref{eq:newlinear}. The term at the empty word in
$\pi(a\omega)$ is $a(1,1)$, as required.

\begin{lemma}\label{l:omega}
The maps $g_a$ on $E=\pi(\sgs)$ admit global $C^{1,\Omega}$
extensions $G_a$ with
\begin{equation}\label{eq:glue}
   DG_a|_E=0,\qquad
   \|G_a\|_\infty+\|DG_a\|_\infty+[DG_a]_\Omega
                                          \le C_0\delta ,
\end{equation}
where $C_0$ is independent of the schedule and $\delta$.
\end{lemma}
\begin{proof}
The residual series is as in Lemma~\ref{l:whitney}, this time
using \eqref{eq:newerror}. If $x,y$ first differ after $n$
letters its difference quotient is at most $C_1\eps_{n+1}$
by \eqref{eq:newcompare}. In Euclidean distance,
\[
       |x-y|\ge\frac{13}{15\sqrt{2}}\,2^{-(A+D+2)n}
                                      \ge 2^{-C(n+1)}.
\]
Extend $\Omega$ constantly past one. We have obtained
\[
       |g_a(x)-g_a(y)|\le C_1\delta\,|x-y|\,\Omega(|x-y|),
       \qquad \|g_a\|_\infty\le C_1\delta .
\]

For the extension by cubes used in \eqref{eq:extension}, at
distance $u>0$ from $E$ the first and second derivatives have
bounds $C_2\delta\Omega(u)$ and $C_2\delta\Omega(u)/u$.
Indeed subtract the nearest value in the partition sum. The
remaining coefficients are bounded by $C_3\delta u\Omega(u)$,
using subadditivity at constant multiples. Take two points a
distance $r\le1$ apart. If one is within $2r$ of $E$ the first
bound, including zero derivative on $E$, gives the result.
Otherwise use the second bound on their segment, where the
distances are comparable to $u>2r$, the smaller endpoint
distance. Here $r\Omega(u)/u\le2\Omega(r)$ by subadditivity.
This gives \eqref{eq:glue}.
\end{proof}

Take $\delta$ small enough compared with $2^{-A-D-2}$
and put $f_a=F_a+G_a$. As before, inversion is a contraction
problem, and $\pi=\Pi$. This yields global uniformly contracting
diffeomorphisms and $Df_a=L_a$ on the attractor. All estimates
are uniform as $\delta\downarrow0$, with the schedule permitted
to depend on $\delta$. If regularity of the inverse is included
in the definition of $C^{1,\Omega}$ diffeomorphism, it follows
as well from the uniform inverse Lipschitz bound, subadditivity
and the formula for the inverse derivative.

\section{The two rates from a successful test}\label{s:test}

Let $\nu$ be an ergodic source with one-frequency $1/2$ and
entropy $h$. In stage $k$ test the reversed prefix of length
$N=kT$, at completed ages $T\le j\le 2T$. Denote by $G_k$ the
event of at least one success there.

\begin{proposition}\label{p:rates}
If almost every sequence belongs to infinitely many $G_k$,
then \eqref{eq:critical} holds almost surely. With eventual
success, the two rates of cylinder contraction are obtained
along the deterministic depths $N_k,W_k$.
\end{proposition}
\begin{proof}
Fix a typical word sequence. Put
\[
       S_j=\sum_{i=1}^j\log d_{\omega_i}=-j+o(j).
\]
Then $\sup_{0\le j\le n}|S_j+j|=o(n)$. For the reversed prefix
of length $n$, expand \eqref{eq:newY} in the original letter
order:
\begin{equation}\label{eq:unfold}
       Y_n=2^{S_n}+\sum_{j=1}^n
               2^{S_{n-j}}\eps_j X_{j-1}.
\end{equation}
The $X$'s in this expression belong to the reading of this
prefix. As $0<X\le1$, it follows that
\[
                2^{-n+o(n)}\le X_n+Y_n\le 2^{o(n)}.
\]
At $n=W_k$ the total reduction of $X$ is at most
$\sum_{i=K}^k B_i=o(W_k)$, since $B_i=W_i/i^2$ and
$W_{i+1}\ge 2W_i$. Thus $\ell(\omega|W_k)/W_k\to A$.

At a successful stage and $n=N$, all $X_{j-1}$ for $j>2T$
are at most $2^{-B}$ because $P_k$ still has its full value
at the successful test. In \eqref{eq:unfold} these terms sum
to at most $n\,2^{-B+o(n)}$. The initial term and the first
$2T$ summands total at most
$(2T+1)2^{-n+2T+o(n)}$. Since $2T/n\to0$ and $B/n\to\infty$,
we obtain $\ell(\omega|N)/N\to A+1$ along successful stages.

Finally \eqref{eq:newcompare} gives the same ball inclusions
\eqref{eq:ball}, and \eqref{eq:newsize} bounds the stopping
depth above and below by positive multiples of the scale
parameter for large scales. Apply the entropy theorem as
in Lemma~\ref{l:inverse}. The two limits of $\ell_n/n$ give
\eqref{eq:critical}, in reversed order.
\end{proof}

\section{Choosing the tests and the source}\label{s:laws}

\begin{proof}[Proof of Theorem~\ref{t:log}]
Take $D>2\beta$ and $A=D+6$. Choose $M$ arbitrarily large
with $\Omega(2^{-M})\ge M^{-\beta}$, allowing real $M$.
At stage $k$ put $T=\lfloor M/(Ck^4)\rfloor$, choosing $M$
so large that all preceding stages are disjoint and
$T\ge 2^{k^2}$. Then $CW\le M$ and
\[
       \log(1/\eps_W)\le \log(1/\delta)+\beta\log M,
                 \qquad \log M=\log T+O(\log k+1).
\]
For all large $k$ there is a fixed $\eta>0$ with
$l\le(1-\eta)\log T$. Start the schedule at such a $K$.
Among the $T$ letters of the reversed prefix at ages
$T+1,\ldots,2T$ take $\lfloor T/l\rfloor$ disjoint blocks.
For independent fair letters
\[
      \nu(G_k^c)\le(1-2^{-l})^{\lfloor T/l\rfloor}
             \le \exp(-T^\eta/(2l)).
\]
These probabilities are summable. Proposition~\ref{p:rates}
gives the conclusion.
\end{proof}

\begin{proof}[Proof of the converse in Theorem~\ref{t:threshold}]
Take $D=4$ and $A=10$. Failure of every power bound gives
arbitrarily large $M$ with
$-\log\Omega(2^{-M})\le M/k^{10}$ for each $k$. As before set
$T=\lfloor M/(Ck^4)\rfloor$, requiring $T\ge 2^{k^2}$ and
$T>W_{k-1}$ when there is a preceding stage. Now
\[
             l/T=O(k^{-6}),
\]
by \eqref{eq:newstage}, since $\log(1/\eps_W)$ is at most
$\log(1/\delta)+M/k^{10}$. Increasing $K$, we can make
$\sum_{k\ge K} k^2 l_k/T_k$ as small as desired.

Introduce independent markers on the two-sided integer axis.
At every site, independently for each $k\ge K$, put a type
$k$ marker with probability $k^2/T_k$. Such a marker forces
a zero there and at the next $l_k-1$ positions. The probability
$\rho$ that a given position is forced is at most
$\sum_{k\ge K} k^2 l_k/T_k$. At the unforced sites read
independent bits, independent also of the markers, with
probability $1/(2(1-\rho))$ of a one. Thus the marginal is
fair. This shift-equivariant function of an independent
sequence of columns is mixing. Conditional on the entire
marker array, the entropy of a length $n$ block, averaged over
the markers, is
\[
         n(1-\rho) H\left(\frac1{2(1-\rho)}\right).
\]
Hence its entropy rate can be made arbitrarily close to one.

Inside the length $T$ test interval of the reversed prefix, at
least $T-l+1\ge T/2$ starting sites in the original order put
a whole length $l$ block in the interval. A type $k$ marker at
any one of them suffices. Thus
$\nu(G_k^c)\le\exp(-k^2/2)$. This gives eventual success
almost surely and proves (iii) implies (i) by
Proposition~\ref{p:rates}.
\end{proof}

This argument does not require the marker array to be recoverable
from the binary sequence. Only the actual binary entropy rate is
used in the dimension formula.

\section{Stationary measures on closed manifolds}\label{s:compact}

Mukherjee \cite[Theorems 1 and 2]{Mu} proves exact
dimensionality for $C^1$ random diffeomorphisms with all
Lyapunov exponents equal and negative, under logarithmic moment
assumptions. With distinct negative exponents the general
bounds, writing $h^{\rm F}$ for Furstenberg entropy, are
\[
         \frac{h^{\rm F}}{-\lambda_{\rm bot}}\le\mi_\mu
           \le\ma_\mu\le\frac{h^{\rm F}}{-\lambda_{\rm top}} .
\]
The extension to distinct exponents is raised in
\cite[Section 1.2]{Mu}. We use base two also for these exponents.

\begin{corollary}\label{c:closed}
On any closed smooth surface there are two $C^1$ diffeomorphisms
with a fair ergodic stationary law satisfying both outer
equalities almost surely, with strict middle inequality.
The derivatives may have any prescribed logarithmic modulus
as in Theorem~\ref{t:log}. There are also examples of failure
of exact dimensionality with a compactly supported nonatomic
driving law on a closed three-manifold, inducing a nonatomic
law even at each point of the stationary support.
\end{corollary}
\begin{proof}
Use the fair example of Theorem~\ref{t:log}. In a sufficiently
large coordinate ball the maps can be realized on a neighbourhood
of $E$ by diffeomorphisms equal to the identity outside that ball.
Here are details of the localization. On a fixed ball about
zero containing $E$ use the factorization
\[
       f_a=F_a\circ(\operatorname{id}+L_a^{-1}G_a).
\]
Choose a smooth cutoff $\eta$ equal to one on the fixed ball
and supported in a slightly larger ball. By the product rule
and \eqref{eq:glue}, the displacement $U_a=\eta L_a^{-1}G_a$ satisfies
\[
 \|DU_a\|_\infty\le
 \|L_a^{-1}\|\,C_0\delta\,(\|\eta\|_\infty+\|D\eta\|_\infty)<1
\]
for small $\delta$. Thus $\operatorname{id}+U_a$ is a global
diffeomorphism, since $x\mapsto y-U_a(x)$ is a contraction
for every $y$. Realize the
linear part of $F_a$ by the time-one map of the vector field
$(\ln L_a)x$, cut off outside a larger ball. Realize translation
by a similarly cut off constant field. Use balls containing
all intermediate trajectories of the required compact sets.
These smooth compositions preserve the modulus bound since
$r=O(\Omega(r))$. Rescale the coordinate construction into a
chart and extend by the identity. Local dimensions and
Lyapunov exponents on the support are unchanged.

On $E$ the original fair stationary law is extreme even among
stationary probabilities on the full manifold. In any nontrivial
convex decomposition both probabilities would be supported on
$E$, where contraction gives uniqueness. On each disjoint
first cylinder the density of the corresponding pushed measure
relative to the stationary law is two, so $h^{\rm F}=1$.
The constant derivatives on $E$ give
$\lambda_{\rm top}=-A$ and $\lambda_{\rm bot}=-A-1$.
Now apply \eqref{eq:critical}.

For a nonatomic driving law take the product with the maps
$z\mapsto 2^{-A}z+t$ on $[0,1]$, with $t$ uniform on
$[0,1-2^{-A}]$, independently at each step and independently
of the letter. The stationary law in the last coordinate has
bounded density by convolution with this uniform law. Its
local dimension is one almost everywhere. By independence,
the stationary law on the product is the product law. Both
local dimensions increase by one, by using the maximum metric.
Apply the same localization in dimension three with uniform
cutoffs for all $t$. The resulting family depends continuously
on $t$ in $C^1$ and is compact, so the logarithmic moment
conditions hold. The last coordinate distinguishes parameters
at every point of the product support. Extremality follows
again by contraction there.
\end{proof}

These examples concern the $C^1$ question. They do not decide
the higher regularity problem for general nonatomic driving
laws discussed in \cite[Section 2.12.2]{BRH}.

\tocgroup{III. The dimension formula without separation}
\section{A scalar observation for the positive result}\label{s:line}

We turn to the converse of the logarithmic examples. Throughout
the rest of the paper the maps $f_a$ form a finite planar
system of uniformly contracting $C^{1,\Omega}$ diffeomorphisms.
The two assumptions used below are
\begin{equation}\label{eq:flat}
    Df_a(x)=L_a\quad(x\in E),\qquad
    \Omega(2^{-n})=O_b(n^{-b})\quad\text{for every }b>0.
\end{equation}
We use Euclidean norms again. Let $0<c<\kappa<1$ bound the
distance ratios on $E$ and the singular values of the $L_a$
from below and above. Such a $c$ exists by compactness and
invertibility. All assertions concern the actual maps, which
need not be affine on $E$. For background, Feng \cite{Fe}
treats the affine case in arbitrary dimension. Nonlinear
systems with triangular structure are studied, under different
hypotheses, in \cite{JL,BK}. Here no triangular form of the maps
is assumed.

\subsection{Moving coordinates}

We first allow any invariant ergodic source $\nu$ on the
two-sided shift and specify a product estimate. We verify
this estimate for independent letters in Section~\ref{s:ld}.
Use the following notation at time $i\in\Z$:
\[
     s_i=(\omega_i,\omega_{i-1},\ldots),\qquad
     x_i=\Pi(\omega_{i+1},\omega_{i+2},\ldots),\qquad
     x_{i-1}=f_{\omega_i}(x_i).
\]
Thus $s_i$ is the past, with the most recent letter first.
Subscripts on random quantities usually indicate a shift of
the sample, and we abbreviate $s_0,x_0$ to $s,x$.
Write $-\chi_1\ge-\chi_2$ for the Lyapunov exponents of the
outward products
\[
                    L_{\omega_{j-m+1}}\cdots L_{\omega_j}.
\]
Here one starts at time $j$ and moves $m$ steps into the past.
The matrix order is that of the coding maps.
If $\chi_1=\chi_2$, exact dimensionality follows directly from
Feng and Hu \cite[Theorem 2.8]{FH}. Indeed the extremal singular
values of the length $n$ prefix product have equal exponential
rates by the subadditive ergodic theorem, with the same rates as
for the past products by stationarity. This is their measure
conformality hypothesis. Assume henceforth $\chi_1<\chi_2$.

By the multiplicative ergodic theorem, the fast line for
outward iteration at time $i$ is determined by $s_i$. It
consists of the vectors contracting at rate $-\chi_2$ or
faster. Choose a measurable unit normal row $\ell_i=\ell(s_i)$
to it. In the corresponding oriented orthonormal frames, with
the fast direction second, write
\begin{equation}\label{eq:tri}
  \ell_{i-1} L_{\omega_i}=\lambda_i\ell_i,\qquad
  \lambda_i^{-1} L_{\omega_i}
       =\begin{pmatrix}1&0\\ b_i&d_i\end{pmatrix}.
\end{equation}
The matrix equality uses input frame $i$ and output frame $i-1$.
The sign of $\lambda_i$ need not be fixed. We have
\[
 |\lambda_i|,\,|\lambda_i d_i|\in[c,\kappa],\qquad
 \EE\log|\lambda_i|=-\chi_1,\qquad
 \EE\log|\lambda_i d_i|=-\chi_2 .
\]
Indeed the second diagonal entry before normalization is
the factor on the fast line, and the determinant gives the
other average. All entries in \eqref{eq:tri} are bounded.

The product assumption is the existence of deterministic
$\gamma>0$, $B\ge1$ and almost surely finite $C_\omega$ such
that for all $j\in\Z$, $m\ge1$,
\begin{equation}\label{eq:pol}
       |d_j\cdots d_{j-m+1}|
          \le C_\omega(2+|j|)^B\,2^{-\gamma m}.
\end{equation}
We will also use this bound for products ending at time zero,
i.e.\ $j=m$. In that case the polynomial is absorbed by reducing
$\gamma$. When restricting to $j\le0$ we take the constant
measurable in $s$ by using the supremum of the requisite
ratios on those indices.

\subsection{Statement of the formula}

Fix a reference point $x_*\in E$. Define the proposed scalar
coordinate on $E$ by taking differences:
\begin{equation}\label{eq:H}
 H_s(x)=\lim_{m\to\infty}
     \frac{\ell_{-m}\big(F_{0,m}(x)-F_{0,m}(x_*)\big)}
                {\lambda_0\cdots\lambda_{-m+1}},
\quad
 F_{j,m}=f_{\omega_{j-m+1}}\circ\cdots\circ f_{\omega_j}.
\end{equation}
The existence of this limit is part of the next theorem.

\begin{theorem}\label{t:formula}
Assume \eqref{eq:flat} and \eqref{eq:pol}. For almost every
past the limit in \eqref{eq:H} exists uniformly and defines a
Lipschitz function on $E$. Put
\[
   h=\sH(\omega_1\mid s),\qquad
   b=\sH(\omega_1\mid s,H_s(x)),\qquad
   r=\sH(\omega_1\mid s,x).
\]
Then the projection of $\nu$ is exact dimensional of dimension
\begin{equation}\label{eq:LY}
         \frac{h-b}{\chi_1}+\frac{b-r}{\chi_2}.
\end{equation}
\end{theorem}

Here the conditional entropies are numbers, averaged over
all the variables in the conditioning. The second term
retains the correction for overlap at the point. The proof
uses disintegrations over a past even when $\nu$ is not
Bernoulli. All spaces involved are standard Borel.

\section{Product bounds for independent and Gibbs sources}\label{s:ld}

\subsection{A direct proof for independent letters}

\begin{proposition}\label{p:poly}
For a Bernoulli source with $\chi_1<\chi_2$, condition
\eqref{eq:pol} holds.
\end{proposition}
\begin{proof}
Discard zero-weight letters. It suffices to show that some
$\theta>0$, $C<\infty$ and $\rho<1$ give
\begin{equation}\label{eq:moment}
          \EE |d_1\cdots d_m|^\theta\le C\rho^m.
\end{equation}
Indeed, choose $\gamma>0$ with $\rho 2^{\gamma\theta}<1$
and $B\theta>1$. By stationarity and Markov's inequality
the probabilities of violations of \eqref{eq:pol} with
constant one are summable over $(j,m)$. Finitely many
violations are absorbed into $C_\omega$.

\smallskip\noindent\emph{No finite invariant set of row lines.}
Let $P$ be the transition on projective rows $[u]\mapsto[uL_a]$
with the letter probabilities. For unit $u$ put
\[
     g([u],a)=\log|\det L_a|-2\log\|uL_a\| .
\]
By \eqref{eq:tri}, $\log|d_i|=g([\ell_{i-1}],\omega_i)$,
and the next letter is independent of the past. For any
stationary law $\xi$ of $P$,
\begin{equation}\label{eq:avg}
         \int \EE_a\, g([u],a)\dd\xi([u])=\chi_1-\chi_2<0.
\end{equation}
To check this, $\xi$ has no atoms, since atoms of maximum
mass would form a finite set invariant under all inverse
actions and hence all actions. For a word product
$M=L_{\omega_1}\cdots L_{\omega_m}$, there is a unit row
$v$ with $\|uM\|\ge|\langle u,v\rangle|\,\|M\|$.
The $\xi$-mass of $|\langle u,v\rangle|\le 2^{-\delta m}$
tends uniformly to zero for fixed $\delta>0$, by compactness
and non-atomicity. On that exceptional set use the bound
$m\log(\kappa/c)$ for the difference of the log norms.
Consequently $m^{-1}\EE\int\log\|uM\|\dd\xi$ tends to
$-\chi_1$. Stationarity telescopes the row norm, proving
\eqref{eq:avg}.

The Ces\`aro averages of the expectations of $g$ are therefore
uniformly negative at some fixed length $m_0$, over all
starting lines. Otherwise empirical averages of the successive
laws along a contradicting sequence of lengths have a
stationary weak limit by compactness and continuity of $P$,
contrary to \eqref{eq:avg}. At this fixed length the sums of
$g$ are bounded, so for sufficiently small $\theta>0$ the
conditional expectation of $2^{\theta\sum g}$ is uniformly
less than one. Iterating over blocks, with a bounded remainder,
gives \eqref{eq:moment}.

\smallskip\noindent\emph{A common invariant line.}
In a fixed orthonormal basis the matrices have the form
\[
                    \begin{pmatrix}a_i&b_i'\\0&e_i\end{pmatrix}.
\]
Here a common row line is equivalent to a common invariant
column line by taking kernels. The two rates are the expectations
of $\log |a_i|$ and $\log|e_i|$, in decreasing order.
Indeed the off-diagonal entry of a product is a sum of $m$
terms involving diagonal subproducts before and after one
index. The errors in both diagonal log prefix sums are $o(m)$
uniformly up to $m$, which gives the upper bound on growth.
The diagonal entries give the reverse bound. Equal rates are
excluded. If the common column line is fast then the covector
line is fixed and \eqref{eq:moment} follows by independence
and negative log drift.

Otherwise $\EE\log|e_i/a_i|<0$. The past-measurable
stationary solution of
\[
              z_i=b_i'/a_i+(e_i/a_i) z_{i-1}
\]
has a finite positive moment. Indeed choose $0<q\le1$ with
$\EE|e_i/a_i|^q<1$ and sum the past series using
subadditivity of the $q$-th power. The row line of $(1,z_i)$
satisfies \eqref{eq:tri}, and the corresponding product of
absolute row factors over $1,\ldots,m$ equals
\[
              |a_1\cdots a_m|
              \frac{\|(1,z_m)\|}{\|(1,z_0)\|}.
\]
The logarithms of these endpoint norms are sublinear in
both time directions, almost surely. The kernel therefore
has fast rate by the determinant, identifying it with the
fast line. In particular
\[
     |d_1\cdots d_m|\le\|(1,z_0)\|^2
                           \prod_{i=1}^m |e_i/a_i| .
\]
Independence from $z_0$ and a sufficiently small positive
moment give \eqref{eq:moment}.

\smallskip\noindent\emph{Remaining finite invariant sets.}
If an invariant set of row lines has at least three elements,
the projective group generated by the letters is finite since a
projective transformation fixing three points is the identity.
Product condition numbers are then bounded. With an invariant
pair and no common line, work in the basis of the two rows.
All maps are monomial and at least one letter interchanges the
two lines. The induced two-state chain is irreducible with
uniform stationary law. Along either initial row the average
log growth equals half the expected log absolute determinant,
by the ergodic theorem for this chain with its independent
letter choices. This holds also when every letter interchanges
the lines. In both cases the two exponents coincide, contrary
to hypothesis.
\end{proof}

\subsection{From singular values to the fast line}

Here is another proof that also covers dependent sources
with suitable large deviations. It uses only the two singular
values in the hypothesis, even though \eqref{eq:pol} refers
to the moving line.

\begin{proposition}\label{p:ld}
Let $\chi_1<\chi_2$. Suppose the logarithms of both singular
values of a length $m$ matrix product have exponential large
deviations about $-m\chi_i$ for each fixed positive tolerance
per step. Then \eqref{eq:pol} holds. In particular,
Theorem~\ref{t:iff}(ii) also holds for Gibbs probabilities
of H\"older potentials on transitive subshifts of finite type.
\end{proposition}
\begin{proof}
Write $M_m$ for the outward product of length $m$ starting
at time zero, and $\sigma_1\ge\sigma_2$ for singular values.
Put $g=\chi_2-\chi_1$ and fix $0<\delta<g/12$. Outside an
event of probability at most $C2^{-c' n}$ we have
\[
 |\log\sigma_i(M_m)+m\chi_i|\le\delta m\qquad(m\ge n,\ i=1,2)
\]
by summation. Let $v_m$ be a unit input vector of least stretch.
As $M_{m+1}$ is obtained by left multiplication with a matrix
between the fixed singular value bounds $c,\kappa$,
\[
 \|M_m v_{m+1}\|\le (\kappa/c)\sigma_2(M_m).
\]
Thus the sine of the angle of the consecutive least-stretched
lines is at most $(\kappa/c)2^{-(g-2\delta)m}$. Summation
bounds their angle to the limiting line by
$C'2^{-(g-2\delta)m}$. The limiting line is the fast line
almost surely. Indeed the actual unit fast vector $v$ has
$\|M_m v\|/\sigma_1(M_m)\to0$ and so approaches the same
line in angle.

Choosing signs at time $n$ gives
\[
 \|M_n v\|\le \sigma_2(M_n)+C'2^{-(g-2\delta)n}\sigma_1(M_n)
                   \le C''2^{(-\chi_2+3\delta)n}.
\]
By \eqref{eq:tri} the product of the $|d_i|$ over these
$n$ steps equals $\|M_n v\|^2/|\det M_n|$, hence is at most
$C'''2^{-(g-8\delta)n}$. Even on the exceptional event this
product is bounded by a fixed exponential in $n$. Taking a
small positive moment gives \eqref{eq:moment} by stationarity,
and the previous summability argument proves \eqref{eq:pol}.

For the stated Gibbs class the required deviations follow
from Gou\"ezel and Stoyanov \cite[Definition 1.3 and
Theorem 1.5(4)]{GS}, applied to the locally constant cocycle
over the inverse shift. Equivalently reverse the order of the
symbol coordinates. The bounds on the two exterior powers
give the bounds on both singular values. Apply
Theorem~\ref{t:formula}, or \cite[Theorem 2.8]{FH} for equal
exponents.
\end{proof}

\section{Constructing the observation on the attractor}\label{s:chart}

For a product from time $j$ to time $j-m$, divide the matrices
by $\lambda_i$ as in \eqref{eq:tri}. Write $M_{j,m}$ for
their normalized product, with $M_{j,0}=I$. It has top row
$(1,0)$ and satisfies
\begin{equation}\label{eq:prod}
       \|M_{j,m}\|\le K_\omega (2+|j|+m)^B,\qquad
       \sup_{m\ge0}\|M_{m,m}\|<\infty
\end{equation}
almost surely. Indeed the lower left entry is the sum of
the $b_i$ times the products of $d$'s from the steps after
them in the order of application. A term with $t$ subsequent
steps uses a product from time $j-m+t$ to $j-m$. The first
bound follows by summing the exponential in \eqref{eq:pol}.
In the second bound the term is at most
$C'_\omega(2+t)^B2^{-\gamma t}$.

\begin{proposition}\label{p:chart}
Almost surely the normalized first coordinates in
\eqref{eq:H} converge uniformly. The limiting function is
Lipschitz and satisfies
\begin{equation}\label{eq:jet}
       H_s(x)-H_s(y)=\ell_0(x-y)+o_s(|x-y|)
                    \qquad(x,y\in E),
\end{equation}
with uniform remainder for this past. Also
\begin{equation}\label{eq:relation}
        H_s(f_{\omega_1}y)=
           H_s(f_{\omega_1}x_*)+\lambda_1 H_{s_1}(y)
                     \qquad(y\in E).
\end{equation}
\end{proposition}
\begin{proof}
Extend $\Omega$ constantly beyond one and allow constants to
depend on the system. Follow a pair $x,y\in E$ from time zero
to time $-m$, writing $v_m$ for the difference in the frame at
$-m$ divided by the signed product of the corresponding
$\lambda$'s. Put $t=|x-y|$. At step $i+1$ its update is
the normalized matrix in \eqref{eq:tri} at time $-i$, plus
a matrix $E_i$ satisfying
\[
                    \|E_i\|\le C\Omega(\kappa^i t).
\]
Indeed apply the mean derivative along the segment between the
two current points and use the derivative at the first endpoint.
The segment need not lie on the attractor. Because the frames
are orthonormal and $|\lambda|\ge c$, the bound holds even
after normalization.

Variation of constants gives the exact expansion
\[
       v_m=M_{0,m}v_0+\sum_{i=0}^{m-1}
                        M_{-i-1,m-i-1} E_i v_i .
\]
Hence $z_m=|v_m|/(2+m)^B$ satisfies
\[
 z_m\le K_s t+C K_s\sum_{i<m}
                (2+i)^B\Omega(\kappa^i\diam E)\,z_i .
\]
Here \eqref{eq:prod} for ends at nonpositive times uses the
past alone. The sum of the coefficients is finite by
\eqref{eq:flat}, so iteration gives $z_m\le K_s' t$,
by bounding the product of one plus the coefficients.
The first coordinate changes at step $i+1$ by at most
$C K_s't(2+i)^B\Omega(\kappa^i t)$. Summation yields
uniform convergence and the Lipschitz bound. Dividing the
sum by $t$ and using dominated convergence as $t\downarrow0$
proves \eqref{eq:jet}. Finally take differences in
\eqref{eq:H} starting at $f_{\omega_1}y,f_{\omega_1}x_*$
and absorb this first step into the product. This gives
\eqref{eq:relation}. All functions are measurable as limits.
\end{proof}

\section{A uniform width estimate inside a typical word}\label{s:tube}

A derivative on $E$ controls small secants to first order.
It need not control their fast component over a long product.
We use the area of a two-column matrix to obtain this control.

\begin{proposition}\label{p:tube}
For almost every sample there is a finite $C_\omega$ such
that for all sufficiently large $n$, uniformly in
$y,z\in F_{n,n}(E)$,
\begin{equation}\label{eq:tube}
       |y-z|\le C_\omega |H_s(y)-H_s(z)|
                                   +2^{-\chi_2 n+o_\omega(n)} .
\end{equation}
\end{proposition}
\begin{proof}
Apply the word at times $n,n-1,\ldots,1$, starting with two
arbitrary points of $E$. Omit the first $m=\lfloor\sqrt n\rfloor$
steps from the linear comparison. After them the two inputs
to the remaining product have distance at most
$\kappa^m\diam E$. As in Proposition~\ref{p:chart}, the
normalized matrices for the particular pair at the remaining
times $n-m,\ldots,1$ are the triangular matrices
\eqref{eq:tri} plus errors of norm at most
\[
                    e_n=C\Omega(\kappa^m\diam E)
                                =O_b(n^{-b})\quad(b>0).
\]
In particular we may apply the \emph{same} matrices also to
a test vector.

All unperturbed subproducts on this interval have norm
$\le P_n=C_\omega(2+n)^B$ by \eqref{eq:prod}, with $P_n\ge1$.
Expanding the perturbed product $Q$ by the number of errors,
\[
       \|Q-M_{n-m,n-m}\|
          \le P_n\big((1+P_ne_n)^n-1\big)=o(1).
\]
By the second bound in \eqref{eq:prod}, the first column $v$
of $Q$ has bounded norm, and $|v_1|\ge1/2$ for all large $n$.
This last use of a fixed output time avoids a growing constant
in front of the projected distance. The determinant $d_i$ of
each unperturbed factor in \eqref{eq:tri} satisfies
$|d_i|\ge c/\kappa$. The factors are uniformly bounded, so
a perturbation of size $e_n$ changes each determinant by a
relative factor $1+O(e_n)$. Multiplication gives
\[
           |\det Q|=(1+o(1))\prod_{i=1}^{n-m}|d_i|
                   =2^{-(\chi_2-\chi_1)n+o(n)}
\]
by $ne_n\to0$ and the ergodic theorem.

Let $w$ be the actual output difference in the final frame and
$u$ the input difference after the omitted steps. Then
$w=(\prod_{i=1}^{n-m}\lambda_i) Q u$. Since $|u|\le\diam E$,
\[
        |\det(v,w)|\le 2^{-\chi_2 n+o(n)}.
\]
More explicitly use the maximum norm in the final frame.
Taking $K\ge1$ with $|v_2|\le K$ and solving for $w_2$ gives
\[
          \|w\|_\infty\le 2|\det(v,w)|+2K|w_1|.
\]
For $t=H_s(y)-H_s(z)$ the condition
$4K|w_1-t|\le\|w\|_\infty$ holds uniformly for all large $n$ by
\eqref{eq:jet}, since the word diameter tends to zero. Hence
\[
       \|w\|_\infty\le4|\det(v,w)|+4K|t| .
\]
The coefficient of the observed distance is independent of
the largest intermediate product norm. Returning to Euclidean
norm gives \eqref{eq:tube}.
\end{proof}

\section{A conditional dimension calculation}\label{s:conditional}

We give the ball argument we need for a stationary family of
measures. It is a conditional version of the differentiation
and entropy argument in projection dimension formulas
\cite{FH,Fe,Mu}. Its purpose here is to allow the small scales
of validity to depend on the entire past.

\begin{lemma}\label{l:conditional}
Suppose we have an ergodic stationary process of states $z_i$,
points $y_i$ in a fixed Euclidean space and finite labels $a_{i+1}$.
Let $M_z$ denote the law of $y_i$ given $z_i=z$. Given $z_i=z$,
choose $a=a_{i+1}$ with probabilities $p_a(z)$. The next state
is $z'=T_a z$, and the conditional law of $y_{i+1}$ given $z,a$
is $M_{z'}$. Suppose
\[
              y_i=\phi_{z,a}(y_{i+1}),
          \qquad q_a(z,y_i)=\Pr(a_{i+1}=a\mid z_i=z,y_i).
\]
Assume that on the support of $M_{z'}$ each relevant map has
distance ratios between fixed constants $0<c<\kappa<1$.
Suppose that at almost every sampled input, the distance ratio
from that point to nearby points in the same support tends to
$R_i\in[c,\kappa]$, a measurable stationary function of the
sample. At isolated points one may use any value in that interval.
Then $M_z$ is exact dimensional for almost every state, with
dimension
\begin{equation}\label{eq:relative}
              \frac{\EE\log(q_{a_1}(z_0,y_0)/p_{a_1}(z_0))}
                        {-\EE\log R_0}.
\end{equation}
All the kernels and maps here are measurable.
\end{lemma}

\begin{proof}
For each relevant $z,a$ put
\[
    M_{z,a}=(\phi_{z,a})_*M_{T_a z},\qquad
    Q_a(z,y,t)=\frac{p_a(z)M_{z,a}(B(y,t))}{M_z(B(y,t))}.
\]
By the mixture identity and differentiation this converges to
$q_a(z,y)$ at almost every sample as $t\downarrow0$.
The variables $-\log Q_{a_1}(z_0,y_0,t)$ have an integrable
common majorant for $0<t\le1$. Indeed, for fixed $z,a$ the
$p_a M_{z,a}$-mass of centres where some such ball has
$Q_a<\delta$ is at most $C\delta$. Cover the centres by
witnessing balls of bounded multiplicity using the Besicovitch
covering theorem, first on bounded regions. Sum this bound
over the finite labels. The resulting exponential tail proves
integrability. Suprema can be taken over rational radii using
open balls and continuity from below. In particular
\[
       e_i(t)=\sup_{0<u\le t}|\log Q_{a_{i+1}}(z_i,y_i,u)
                             -\log q_{a_{i+1}}(z_i,y_i)|
       \quad\text{satisfies}\quad \EE e_i(t)\to0 .
\]

Fix $0<t<1$ and at each step let $R_i^+,R_i^-$ bound from
above and below the distance ratios from $y_{i+1}$ at positive
input distances less than $t$. Use the supremum and infimum
including $R_i$ itself. These bounds are measurable, for
example by testing open inequalities for positive conditional
measure on the support. Both converge to $R_i$ as $t\downarrow0$.
For a terminal time $n$ put
\[
              r_i^\pm=(ct/2)\prod_{j=i}^{n-1}R_j^\pm,
                    \qquad 0\le i\le n .
\]
The inverse image of the plus ball of radius $r_i^+$ contains
the input ball of radius $r_{i+1}^+$ on its support. That
of the minus ball is contained in the corresponding minus
input ball, since the global lower ratio first forces input
distance below $t$. Thus at each step
\[
   M_{z_i}(B(y_i,r_i^+))\ge
       \frac{p_{a_{i+1}}(z_i)}
            {Q_{a_{i+1}}(z_i,y_i,r_i^+)}
            M_{z_{i+1}}(B(y_{i+1},r_{i+1}^+)),
\]
and for minus the inequality is reversed.

Multiply over $i$ and take negative logarithms. For the plus
inequality restrict to times $n$ at which the terminal ball of
radius $ct/2$ has mass bounded below by a fixed positive
constant, chosen so this event has positive probability.
The ergodic theorem gives such times with positive limiting
frequency and consecutive ratios tending to one. Its effect
on the terminal log mass divided by $n$ therefore vanishes.
For the minus inequality use terminal mass at most one.
Writing $J$ for the numerator of \eqref{eq:relative}, the
ergodic theorem gives upper local dimension at most
$(J+\EE e_0(t))/\EE[-\log R_0^+]$ and lower local dimension
at least $(J-\EE e_0(t))/\EE[-\log R_0^-]$. The bounds at
the selected radii suffice since their negative logs grow
linearly with time and consecutive such logs have ratio
tending to one. Let $t$ decrease to zero through a sequence
and use dominated convergence.
\end{proof}

\section{Conditioning first on a history, then on the scalar}
\label{s:scalar}

Let $\nu_s$ denote the conditional future law given $s$,
$\mu_s=\Pi_*\nu_s$, $\eta_s=(H_s)_*\mu_s$ and
$\mu_{s,u}$ the conditional law of $x$ given $s,H_s(x)=u$.
We now prove
\begin{equation}\label{eq:two}
        \dim\eta_s=d_1:=\frac{h-b}{\chi_1},\qquad
        \dim\mu_{s,u}=d_2:=\frac{b-r}{\chi_2}
\end{equation}
with almost sure exact dimensionality in both statements.

For the first apply Lemma~\ref{l:conditional} with states
$s_i$, points $u_i=H_{s_i}(x_i)$ and labels $\omega_{i+1}$.
The law of $x_{i+1}$ given $s_i,\omega_{i+1}$ is
$\mu_{s_{i+1}}$ since these data give precisely the next past.
By \eqref{eq:relation} the scalar branch is a similarity of
ratio $|\lambda_{i+1}|$. The expected log probability ratio
is $h-b$.

For the second take states $(s_i,u_i)$, points $x_i$ and
the same labels. Given the current state and label, the next
state is determined by inverting the scalar similarity.
Conversely the next state determines the current one and
the label by deleting the most recent symbol and applying
the similarity. Thus the conditional input law is exactly
$\mu_{s_{i+1},u_{i+1}}$, including in the presence of overlaps.
The branch on points is $f_{\omega_{i+1}}$. The conditional
support lies in the closed level set of $H_{s_{i+1}}$ in $E$.
By \eqref{eq:jet} its short secants approach the fast line
in direction. The distance ratio therefore tends to
$|\lambda_{i+1}d_{i+1}|$ by differentiability and
\eqref{eq:tri}. The expected log probability ratio now equals
$b-r$, proving \eqref{eq:two}.

\subsection{Adding dimensions from below}

We detail the slicing step because the function $H_s$ need
only be Lipschitz on the attractor. Fix a typical past. For
each $\delta>0$, exhaust a full $\mu_s$-measure set by
countably many sets on which
\[
 \eta_s(B(u,t))\le C t^{d_1-\delta},\qquad
 \mu_{s,u}(B(x,t))\le C t^{d_2-\delta},
           \qquad u=H_s(x),\quad 0<t<1.
\]
These sets exist by \eqref{eq:two}. Restrict $\mu_s$ to any
one of them. A ball of radius $t$ meeting the set projects
inside an interval of radius $2(1+\Lip H_s)t$ centred at
such a projected point. On each level meeting the restricted
ball choose a point of the set in the ball and use radius
$2t$ about it in the second estimate. The bound does not
depend on the choice. Disintegration gives restricted mass
$O_{s,C,\delta}(t^{d_1+d_2-2\delta})$. Differentiating the
restriction relative to $\mu_s$ gives
\begin{equation}\label{eq:slice}
               \mi_{\mu_s}(x)\ge d_1+d_2
                   \qquad\text{almost surely}.
\end{equation}

\section{Adding dimensions from above with overlaps}\label{s:join}

\subsection{Counting prefixes at a given point}

We will use the following two almost sure information limits,
with $w=\omega_1\cdots\omega_n$:
\begin{equation}\label{eq:prefix}
    -\frac1n\log\nu_s[w]\longrightarrow h,\qquad
    -\frac1n\log\nu_{s,x}[w]\longrightarrow r.
\end{equation}
Here $\nu_{s,x}$ conditions the future also on the exact
point $x$. The first is the chain rule and the ergodic theorem.
For the second observe that the data $(s,x,\omega_1,\ldots,
\omega_i)$ and $(s_i,x_i)$ determine each other, since each
branch is invertible. The chain rule thus uses precisely the
one-letter probabilities conditioned on the shifted past and
point. These log informations are integrable by finiteness of
the alphabet.

Fix $0<\delta<\chi_2$ and set $t_n=2^{-(\chi_2-\chi_1)n}$. On almost
every sample, for a set of integers $n$ of density one,
\begin{equation}\label{eq:scalarGood}
 \eta_{s_n}(B(u_n,t_n))
               \ge 2^{-(\chi_2-\chi_1)(d_1+\delta)n}.
\end{equation}
Indeed the events that the analogous bound at time zero holds
for \emph{all} scales $t_j$ with $j\ge m$ increase to full
probability as $m\to\infty$. Apply the ergodic theorem to each
of these fixed events, and at a visit at time $n\ge m$ use
the scale $t_n$.

For each such prefix consider all continuations whose scalar
coordinate at time $n$ belongs to this ball. Their images are
within
\[
                       2^{-(\chi_2-\delta)n}
\]
of $x$, for all large $n$. Indeed \eqref{eq:relation} multiplies
the scalar difference by
$|\lambda_1\cdots\lambda_n|=2^{-\chi_1 n+o(n)}$.
Apply Proposition~\ref{p:tube} and absorb the sublinear error.
We may impose the tube estimate with the displayed radius,
\eqref{eq:scalarGood}, and
\[
          \nu_s[w]\ge2^{-(h+\delta)n},\qquad
          \nu_{s,x}[w]\le2^{-(r-\delta)n}
\]
as simultaneous good conditions at time $n$. Their indicator
has time average one almost surely.

Disintegrate over $(s,x)$. By bounded convergence, for almost
every such pair the conditional probabilities of the good
conditions have Ces\`aro average one. For a density-one set
of $n$ they are at least $1/2$. At each such time at least
$\frac12 2^{(r-\delta)n}$ distinct prefixes have good witnesses
over this \emph{same} pair. For each choose one good witness.
Under the law $\nu_s$, not conditioned on the point, each
corresponding set of continuations including its prefix has
mass at least
\[
                 2^{-(h+\delta)n}
                    2^{-(\chi_2-\chi_1)(d_1+\delta)n}.
\]
This follows because the continuation law given $s,w$ is
$\nu_{s_n}$. The sets in the symbolic space are disjoint
although their images can overlap. All are counted by the
one ball about $x$. Since consecutive good times have ratio
tending to one, this proves
\[
    \ma_{\mu_s}(x)\le
        \frac{h-r+(\chi_2-\chi_1)d_1}{\chi_2}
                    =d_1+d_2
\]
by letting $\delta\downarrow0$. Together with
\eqref{eq:slice}, the conditional law $\mu_s$ is exact
dimensional of the asserted dimension.

\subsection{Removing the past}

For independent letters we already have $\mu_s=\mu$. For
completeness consider any source in Theorem~\ref{t:formula}.
At the sampled point, let $Q_n$ denote its half-open dyadic
square of side $2^{-n}$. We claim
\begin{equation}\label{eq:nopast}
                \log\mu_s(Q_n)-\log\mu(Q_n)=o(n)
                          \quad\text{almost surely}.
\end{equation}
For one direction the pairs with
$\mu_s(Q_n)<2^{-\delta n}\mu(Q_n)$ have probability at most
$2^{-\delta n}$ by summing over squares. For the other, take
the prefix of length $\lceil Cn\rceil$ with $C$ so large
that its image diameter is less than $2^{-n}$. By the
unconditional entropy theorem and \eqref{eq:prefix} its
conditional to unconditional probability ratio is eventually
at most $2^{\delta n}$. For each square $Q$ let $Q^+$
be the union of it and its eight neighbours. All prefixes
whose images meet $Q$ have images contained in $Q^+$.
On a fixed past, count only those prefixes satisfying the
probability ratio bound. For squares
with $\mu_s(Q)>2^{2\delta n}\mu(Q^+)$ the conditional probability
from the indicated prefixes is at most
$2^{\delta n}\mu(Q^+)\le2^{-\delta n}\mu_s(Q)$ per square.
Moreover $\mu(Q_n^+)\le2^{\delta n}\mu(Q_n)$ eventually almost
surely since the probability of the contrary is at most
$9\cdot2^{-\delta n}$ under $\mu$. Summation and
Borel--Cantelli now give \eqref{eq:nopast}. The same neighbour
comparison holds conditionally for $\mu_s$. The inclusions of
$Q_n$ in the ball of radius $2^{1-n}$, and of the ball of
radius $2^{-n}$ in $Q_n^+$, transfer the local dimensions.
This proves Theorem~\ref{t:formula} and, by
Proposition~\ref{p:poly}, finishes Theorem~\ref{t:iff}.

\par\medskip
\noindent\textbf{Formal verification.}
The Lean files verify parts of the coding and scheduling arguments,
the modulus estimates and several steps in the dimension bounds.
The choice of the infinite schedules and the full proofs of the two
regularity criteria are given in the text.
\par\medskip
\par\noindent{\small\href{https://github.com/AxelHu/lean-formalizations/tree/31222ab6c3c13ea4542ad1acd637ce486f484194/critical-contractions}{Lean proofs and reproduction guide}\quad\textperiodcentered\quad\href{https://github.com/AxelHu/lean-formalizations/blob/31222ab6c3c13ea4542ad1acd637ce486f484194/critical-contractions/Routes.lean}{Formal statements}}\par\medskip
\phantomsection
\addcontentsline{toc}{section}{References}
\begingroup\small
\begin{thebibliography}{10}
\raggedright
\setlength{\itemsep}{3pt}\setlength{\parskip}{0pt}

\bibitem{BBFLX}
S.~Baker, A.~Banaji, D.-J.~Feng, C.-K.~Lai and Y.~Xiong,
\href{https://arxiv.org/abs/2509.22084}{Distinct dimensions for
attractors of bi-Lipschitz iterated function systems},
arXiv:2509.22084.

\bibitem{BK}
B.~B\'ar\'any and A.~K\"aenm\"aki,
\href{https://arxiv.org/abs/2308.09590}{Dimension of planar
non-conformal attractors with triangular derivative matrices},
arXiv:2308.09590.

\bibitem{BRH}
A.~Brown and F.~Rodriguez Hertz,
\href{https://arxiv.org/abs/2611.41798}{Entropy formula for
Furstenberg entropy: invariance principle and exact dimensionality
of contracting stationary measures}, arXiv:2611.41798.

\bibitem{DS}
T.~Das and D.~Simmons,
\href{https://doi.org/10.1007/s00222-017-0725-5}{The Hausdorff
and dynamical dimensions of self-affine sponges: a dimension gap
result}, \href{https://arxiv.org/abs/1604.08166}{arXiv:1604.08166}.

\bibitem{Fe}
D.-J.~Feng, \href{https://arxiv.org/abs/1901.01691}
{Dimension of invariant measures for affine iterated function systems},
arXiv:1901.01691.

\bibitem{FH}
D.-J.~Feng and H.~Hu,
\href{https://arxiv.org/abs/1002.2036}
{Dimension theory of iterated function systems}, arXiv:1002.2036.

\bibitem{GS}
S.~Gou\"ezel and L.~Stoyanov,
\href{https://arxiv.org/abs/1610.05547}{Quantitative Pesin
theory for Anosov diffeomorphisms and flows}, arXiv:1610.05547.

\bibitem{JL}
N.~Jurga and L.~D.~Lee,
\href{https://arxiv.org/abs/2012.03314}{Ledrappier--Young formulae
for a family of nonlinear attractors}, arXiv:2012.03314.

\bibitem{Mu}
S.~Mukherjee, \href{https://arxiv.org/abs/2609.10538}
{Exact dimensionality of stationary measures for random
diffeomorphisms with all Lyapunov exponents equal and negative},
arXiv:2609.10538.

\bibitem{W}
H.~Whitney, \href{https://doi.org/10.1090/S0002-9947-1934-1501735-3}
{Analytic extensions of differentiable functions defined in closed sets},
Trans.\ Amer.\ Math.\ Soc.\ \textbf{36} (1934), 63--89.
\end{thebibliography}
\endgroup
\end{document}